\documentclass[12pt,a4paper]{article}
\usepackage[margin=29mm,headheight=16pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{booktabs,array,enumitem,tabularx}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\definecolor{ink}{RGB}{20,58,87}
\definecolor{sea}{RGB}{0,99,99}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,bookmarksnumbered=true]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\newcommand{\C}{\mathbb C}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Mat}{Mat}
\allowdisplaybreaks[2]
\title{The Degree of the Determinant Orbit Closure\\ and Universal Quadratic Sections\\ in Optimal Dimension}
\author{David Ganz}
\date{December 2026}
\hypersetup{pdfauthor={David Ganz},pdftitle={The Degree of the Determinant Orbit Closure and Universal Quadratic Sections in Optimal Dimension},pdfdisplaydoctitle=true}
\begin{document}
\maketitle

\begin{abstract}
The orbit closure of the determinant of order $k$ over the complex
numbers has degree $k^{\Theta(k^4)}$. Its second Taylor image at the
identity is linear, whereas through every order $3\le j\le k$ the
closed image has degree $j^{\Theta(k^4)}$, uniformly in $j$.
Fourth-order Taylor coefficients realize all quadratic schemes in
$\Theta(k^4)$ variables as affine-linear sections supported entirely
on the orbit, including their nonreduced structure. The variable
scale is optimal up to a constant factor. We obtain analogous
results for symmetric determinants and Pfaffians.
For a fixed linear observation map at each size, membership on a
Boolean family is NP-complete and the Hilbert--Samuel multiplicity
of the full observed variety counts satisfying assignments.
At every negative input, every separating polynomial for this
observed variety has degree $2^{\Omega(k^4)}$.
We also construct a scalar polynomial from determinant coefficients
requiring $\Omega(n\log n)$ nonscalar multiplications in $n$ input
coordinates, even under coefficientwise approximation.
\end{abstract}

\begingroup
\small
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{0em}{2.1em}}
\makeatother
\tableofcontents
\endgroup

\section{Introduction}\label{in:start}

How many different determinants satisfy a general collection of linear
conditions on their coefficients? A determinant here is a polynomial,
so two matrices of linear forms defining the same polynomial count
as one answer. Assume the order is $k$, the ambient number of
variables is $k^2$, and the number of conditions is chosen to leave
only finitely many answers. The geometric degree counts these
answers over the complex numbers. We prove that its logarithm has
order $k^4\log k$.

There is a more local way to ask this question. Put a matrix of
variables $X$ near the identity and consider the expansion of a form
$G$ along $I+tX$. Suppose one can ask for linear combinations of
its coefficients only through order $j$ in $t$. How much of the
geometry is already present? At the second order the generic
possibilities are exhausted by a free choice of a symmetric pairing.
At the next order there are enough constraints to recover the
symmetrized matrix multiplication law.
At order four all products of pairs from a list of order $k^4$
independent parameters become available as linear observations.
The distinction between recovering the products by computation and
reading them by linear functions is important. The latter operation
turns nonlinear equations on those parameters into linear conditions
on the input polynomial.

\subsection{Statements at a glance}

Let $Z_k$ be the closure of the orbit of $\det_k$ under all
invertible linear substitutions on the $k^2$-dimensional matrix
space. The ambient vector space consists of homogeneous forms of
degree $k$. All orbit closures and image closures carry their reduced
structure. All scheme intersections use the sum of the defining
ideals unless we explicitly take the underlying set. Write
\[
         J_j=\overline{\big\{
       \big([t^a]G(I+tX)\big)_{0\le a\le j}:G\in Z_k\big\}}.
\]
Thus $J_k$ contains the full polynomial as its highest coordinate.
We use degree in the given embedding. The following table separates
the main conclusions according to the object being measured.

\begin{table}[htbp]
\centering\small
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.31\linewidth}X@{}}
\toprule
Object & Conclusion for ordinary determinants\\
\midrule
Full orbit closure & $\deg Z_k=k^{\Theta(k^4)}$.\\[3pt]
Closed Taylor image & $\deg J_2=1$ and
$\deg J_j=j^{\Theta(k^4)}$ for $3\le j\le k$.\\[3pt]
One affine section & $\lfloor k/8\rfloor^4$ free variables
with every quadratic product a fourth-order linear reading.\\[3pt]
Closed linear images of $J_4$ & The worst set-theoretic defining
degree is $2^{\Theta(k^4)}$. An explicit family attains this scale.\\[3pt]
Full observed local ring & On the Boolean inputs of
Theorem~\ref{cnt:main}, multiplicity counts the witnesses exactly.\\[3pt]
A scalar polynomial in the substitution and probes &
$\Omega(k^4\log k)$ products, allowing free linear operations
and limits.\\
\bottomrule
\end{tabularx}
\caption{Degree counts intersections, defining degree controls equations,
and local multiplicity is an invariant of a specified point.}
\label{in:table}
\end{table}

The growth and universality statements also hold, with absolute changes of constants,
for the determinant of a symmetric $k$ by $k$ matrix and for the
Pfaffian of an alternating $k$ by $k$ matrix of even size. For the
Pfaffian the last available order is $k/2$. In those cases the
expansion takes place at a fixed nonsingular matrix of the corresponding
symmetry type. The complexity construction for observations uses these
same three families. The scalar circuit application will be proved for
the ordinary determinant.

\subsection{How the order enters the estimate}

The upper bound has a simple explanation. A linear substitution on
matrices has $k^4$ parameters. In the full expansion the coefficients
have degree $k$ in those parameters, giving an upper bound of
$k^{k^4}$ by a degree estimate for polynomial maps. To retain the
dependence on $j$ one first normalizes the representing matrix at
the identity. This reduces the parameter degree through order $j$
to at most $j+1$. A matching lower bound in logarithmic scale has to
take account of the large redundancy in the substitution space and of
substitutions along which the determinant vanishes identically.

Our first step is an identity on an open chart. Define a formal series
\[
       g(X)=\log\big(G(I+X)/G(I)\big)
\]
at a point with $G(I)\ne0$. On an actual orbit point, after the
normalization just mentioned, this is the trace of the matrix
logarithm. Its first three derivatives at the origin determine the
linear trace, the trace pairing, and a multiplication. To see how
the multiplication enters, suppose for a moment that $G$ is the
standard determinant. Write $H=-D^2g(0)$. Then
\[
 H(X,Y)=\tr(XY),\qquad
 \tfrac12 D^3g(0)[X,Y,Z]
     =H\left(\tfrac12(XY+YX),Z\right).
\]
The nondegenerate pairing makes the product recoverable.
Its powers recover the higher logarithmic derivatives on the diagonal,
so one recovers the original form. All denominators in this argument
are functions of the value and the lower-order data. The identities
therefore continue to hold on the open part of the closure, including
after restriction to nonreduced schemes.

For an example, in one direction put $p_i=\tr(X^i)$. The fourth
coefficient of the standard determinant is
\[
 [t^4]\det(I+tX)=
 \frac{p_1^4-6p_1^2p_2+3p_2^2+8p_1p_3-6p_4}{24}.
\]
For the reconstructed product $p_4$ is the pairing of the recovered
square with itself. Fixing the first two orders thus makes the fourth
order at most quadratic in the third. To extract many independent
quadratics, the issue is to find coordinates where those quadratic
expressions range over every product we need.

For the lower bound on degree, we take a family of maps $X\mapsto
X+S(X)$ for linear operators $S$ with $S^2=0$. The trace pairing
stays fixed. Certain cubic readings remain affine-linear in $S$.
A rigidity argument shows that constraining those readings isolates
precisely the intended orbit points. This is the step that permits us
to use the degree of the ambient variety to bound a count made on a
specially chosen family. A high-degree curve in a linear space by
itself supplies no such lower bound.

The resulting proof has two cases. For order three we use a dimension
estimate on pairs of matrix spaces whose products all vanish. For
larger orders we require that the image of each selected matrix unit
belong to a linear space with a prescribed minimum nonzero rank.
A coefficient of order $2r$ then detects each nonzero image by a
homogeneous form of degree $r$ in the parameters. A collection of
such forms with only the origin in its common zero set yields $r^D$
distinct points on a suitable further linear cut, where $D$ is the
dimension of the shear family. We can keep $D$ proportional to $k^4$
while taking $r$ proportional to the available Taylor order.

\subsection{From products to schemes}

For the second question we make a different choice of $S$.
Take four disjoint rectangular positions for the inputs of a shear.
The first and second positions carry copies of the same parameter
matrix. The other two carry its negative adjoints, which keep the
pairing unchanged. Each cubic reading that we use follows a cycle of
three matrix entries. It contains one unknown edge. By directing
two such unknown edges through a four-cycle we isolate a product.
The remaining edges select the indices of the desired factors.
Section~\ref{qp:sections} gives the exact matrix units.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[>=Stealth,pt/.style={circle,inner sep=1.9pt,fill=ink},
known/.style={->,ink,thick},var/.style={->,sea,very thick}]
\node[pt] (a) at (0,0) {};
\node[pt] (b) at (3.2,0) {};
\node[pt] (c) at (1.6,2.1) {};
\draw[var] (a)-- node[below] {$x_i$} (b);
\draw[known] (b)--node[right] {$1$} (c);
\draw[known] (c)--node[left] {$1$} (a);
\node at (1.6,-1) {Cubic reading};
\node[pt] (d) at (6.3,0) {};
\node[pt] (e) at (9.7,0) {};
\node[pt] (f) at (9.7,2.1) {};
\node[pt] (g) at (6.3,2.1) {};
\draw[var] (d)--node[below] {$x_i$} (e);
\draw[known] (e)--node[right] {$1$} (f);
\draw[var] (f)--node[above] {$x_j$} (g);
\draw[known] (g)--node[left] {$1$} (d);
\node at (8,-1) {Quartic reading};
\end{tikzpicture}
\caption{A schematic trace computation. Each arrow corresponds to a
matrix entry in the cyclic product. The second reading gives
$-x_ix_j$ with our convention for the determinant expansion.
The matrix construction separates the slots even when $i=j$.}
\end{figure}

For instance, consider a circuit evaluating $x^4-y^3$. Introduce
coordinates $u,v,w$ for $x^2,y^2,vy$. The four constraints
\[
          u=x^2,\qquad v=y^2,\qquad w=vy,\qquad u^2=w
\]
are linear equations in the observed list of variables and pairwise
products. Eliminating $u,v,w$ in that order returns the original
coordinate ring. The same argument with $u^2=0$ in place of $u^2=w$
gives $x^4=0$, including the nilpotent $x$. In the second example,
replacing the equation by its reduced support would erase the entire
effect of the two squaring operations.

The number of available variables in our construction cannot grow
faster than the dimension of the orbit closure because the unconstrained
system itself is allowed. The bound $\Theta(k^4)$ is therefore optimal
in order. In particular a division-free circuit system with $m$ inputs
and $s$ binary multiplication gates can be realized in matrix order
$O((m+s+1)^{1/4})$. This measures the matrix order, with no restriction
on the number of linear equations needed to describe the section.
The result improves the dependence on the number of gates in the
earlier determinant construction of \cite[Appendix~A.4]{ctxGanzFive}.

\subsection{From schemes to one observed point}

An intersection theorem allows the cutting equations to vary. In an
observation problem we instead fix a linear map $\pi$ and ask whether
a prescribed vector belongs to $\overline{\pi(Z_k)}$. Even when
there is no exact lift, there may be a sequence of lifts whose
observations tend to the vector. The observation map used here keeps
all lower orders and most of the third order. What it omits in the
third order is exactly a space of parameters for the chosen family.
It then records quadratic functions of those parameters at order four.

A convenient example records $x_i^2$ for every $i$ and a list of
linear combinations $Ax$. For a prescribed list of square values
$a_i\ne0$ one might expect the problem to be simply a choice of signs.
Two additional facts make this useful. First, over an open neighborhood
of the specified data the entire map is finite. Second, when no
column of $A$ vanishes it is birational there. The points with fixed
square data are allowed to have many lifts, although a general point
has just one. On the slice the normalization is smooth above every
point. Each lift with nonzero coordinates contributes exactly one to
the local multiplicity of the observed variety.

When some $a_i$ vanish the contribution changes. If $Z$ indexes
the zero squares, then each lift contributes
$2^{|Z|-\operatorname{rank}A_Z}$, where $A_Z$ consists of the
corresponding columns. This formula detects all ranks of column
submatrices by taking the local multiplicity at general points of
coordinate subspaces in the parameter space. The same calculation
describes the preimage of the singular locus as an arrangement of
linear subspaces. Both statements concern the full target local ring.

Finally, by choosing $A$ to implement Boolean verification, we obtain
a fixed observation map at each size for which the point encodes a
Boolean formula. Positive instances have actual lifts and the local
multiplicity counts the satisfying assignments exactly. An additional
group of hidden signs forces the exponential degree of every equation
that separates a negative query. In particular even the negative inputs
of this one family cannot be separated by small formulas or small
algebraic branching programs with affine inputs.

\subsection{Reading guide}

The geometric degree proof occupies Sections~\ref{dp:start}--\ref{dp:large}.
The explicit construction for arbitrary systems starts separately in
Section~\ref{qp:sections}. It uses the reconstruction identities,
but the general degree estimate is not needed for that construction.
Section~\ref{qp:types} and the following section treat the other two
matrix families. Section~\ref{mon:sec} follows two concrete systems
through a collision of all their solutions. Sections~\ref{loc:finite}
and~\ref{loc:mult} give the algebraic argument for projection and
multiplicity. Sections~\ref{mat:sec} and~\ref{cnt:start} can then be
read independently. The scalar circuit application in
Section~\ref{cost:sec} returns to the minimum-rank construction of
Section~\ref{dp:large}.

\section{Orbit geometry, observations and earlier universality results}
\label{ctx:context}

\subsection{What the degree measures}

Consider a homogeneous form \(F\) of degree \(k\) on a complex vector space
\(V\). A linear change of variables acts on the arguments of \(F\). In the
case \(V=\operatorname{Mat}_k(\mathbb C)\), \(F=\det_k\), the object of
interest is
\[
 Z_k=\overline{\{F\circ T:T\in\operatorname{GL}(V)\}}
     \ \subseteq\ \operatorname{Sym}^k V^* .
\]
The group action on forms may alternatively be defined using \(T^{-1}\),
which gives the same set. The equality
\[
 Z_k=\overline{\{F\circ T:T\in\operatorname{End}(V)\}}
\]
follows from density and regularity. Keeping the bars in this second
formula matters. A limit of outputs need not come from a convergent
choice of representing matrices.

The geometric complexity theory program of Mulmuley and Sohoni
\cite{ctxMS} considers orbit closures as embedded varieties. For example,
one asks about the position of a particular padded polynomial relative to
\(Z_k\). Our degree problem can be formulated without a second polynomial.
A general linear space of complementary dimension in the projective
coefficient space meets \(\mathbb P Z_k\) in \(\deg Z_k\) points counted
with multiplicity. Over \(\mathbb C\) the general intersection is reduced,
and avoids the boundary of the dense projective orbit. Indeed that boundary
has strictly smaller dimension. Thus the enumerative question concerns the
number of distinct projective forms, even when all forms in the answer
represent the very same polynomial up to changes of variables.

Counting substitutions in place of forms would change the problem. The
linear transformations \(X\mapsto AXB^{-1}\), with \(A,B\) in
\(\operatorname{SL}_k\), already supply a positive-dimensional stabilizer
for \(k\ge2\). There is also indeterminacy in the projective map
\[
 \mathbb P\operatorname{End}(V)\dashrightarrow
          \mathbb P\operatorname{Sym}^k V^*,\qquad
             [T]\longmapsto[\det_k\circ T].
\]
For instance, every nonzero \(T\) with image in the matrices whose last
row vanishes is in its base locus. Even if one cuts the parameter space
to lower its dimension, the degree of the defining polynomials of this
rational map by itself does not give a formula for the degree of its image.

The degree of a linear orbit is a classical enumerative invariant. Aluffi
and Faber \cite{ctxAF} give an algorithm for orbit degrees of plane curves
under \(\operatorname{PGL}_3\). In that problem the dimension of the
underlying space of variables is fixed as the degree varies. Here the
dimension of the variable space is \(k^2\), and the dimension of the
substitution space is \(k^4\). The exponent in our estimate comes from
using a positive fraction of this latter space as genuinely independent
parameters of forms. A large family of substitutions is only the first
step. The construction must also allow linear equations in the
\emph{coefficients of the forms} to isolate the family and cut out many
distinct points on it. Otherwise a high-degree subvariety inside a
low-degree ambient variety would give a spurious degree argument.

Several invariants of the determinant orbit have different roles in the
literature. B\"urgisser and Ikenmeyer \cite{ctxBI} study a fundamental
special-linear invariant relating the coordinate rings of an orbit and its
closure. H\"uttenhain and Lairez \cite{ctxHL} describe the boundary of the
projective orbit of the determinant of order three. The constructions of
Landsberg, Manivel and Ressayre \cite{LMR} use hypersurfaces with
degenerate duals, and Sheshadri \cite{ctxSh} studies gaps in determinantal
complexity on the boundary. Questions about the degree of an invariant
function, the geometry of the boundary, and the degree of the full closure
can be separated here. In particular the lower bounds for the full
degree in this paper will use sections supported entirely on the orbit.

\subsection{Degree, equations and multiplicities}

Write \(D_{\rm set}(X)\) for the least integer \(D\) such that an affine
variety \(X\) is the common zero set of polynomials of degree at most
\(D\) in the given coordinates. Let \(\pi\) be linear and put
\(Y=\overline{\pi(X)}\). For an irreducible variety the standard degree
comparisons give
\[
             D_{\rm set}(Y)\le\deg Y\le\deg X.
\]
The proofs below will recall the projection arguments. One useful feature
of this pair of inequalities is its direction. A point of \(Y\)'s
ambient space requiring high degree to separate from \(Y\) gives a
lower bound for \(\deg X\). It need not give the same bound for
\(D_{\rm set}(X)\). A polynomial in the full coordinates of \(X\) can use
all the coefficients forgotten by \(\pi\).

Here is a concrete comparison that also applies when the projection
is an isomorphism onto a closed image. For \(m\ge2\) take the affine
curve
\[
 C_m=\{(x_0,\ldots,x_m):x_i=x_{i-1}^2,\ 1\le i\le m\}.
\]
Its coordinate ring is \(\mathbb C[x_0]\), and its general hyperplane
section is given by
\[
       a+\sum_{i=0}^{m} b_i x_0^{2^i}=0 .
\]
It has \(2^m\) distinct roots generically, since one can specialize to
\(x_0^{2^m}-1\). The curve therefore has degree \(2^m\), although
\(D_{\rm set}(C_m)=2\). It is nonlinear and its displayed equations are
quadratic. The projection retaining \(x_0,x_m\) has image the graph of
\(x_m=x_0^{2^m}\). The inverse is regular, yet now every nonzero equation
has degree at least \(2^m\) by divisibility by the graph equation.
This example illustrates why we state separately the degree of a
Taylor image, the degrees required after further observations, and the
size of an individual separating polynomial.

The same distinction is necessary in comparing our conclusions with
earlier lower bounds. In \cite[Appendix~A.1]{ctxGanzFive} a line meets
the determinant orbit closure of size \(k\) in a finite set of
\(2^{\Omega(k^2)}\) or more points. Restriction to that line gives a
lower bound for \(D_{\rm set}(Z_k)\) itself. The line comes from
homogenizing polynomials of degree at most four. In the present paper
the number four has a different meaning. It bounds the Taylor order of
observations at a nonsingular matrix, while the underlying forms are
homogeneous determinants of size \(k\). In particular the projected
fourth-order bound here does not replace the earlier unprojected bound
by a fourth-power exponent.

There is also a convex-geometric approach to degree. Kaveh and
Khovanskii \cite{KK} express degrees in the presence of a reductive
group action by means of convex bodies, extending the spherical case.
For $Z_k$ the full substitution group acts on the cone, whereas
fixing the base point $I$ in the Taylor problem makes only the
subgroup fixing that point immediately available. Our bounds compare
the different orders by constructing finite sections for each of
these embeddings directly.

Another comparison involves the coordinate-ring Hilbert function. For
an affine cone \(X\) with nonempty projectivization of dimension \(a\),
the leading term of the Hilbert polynomial of its homogeneous coordinate
ring is \((\deg X)t^a/a!\). For a group-stable cone, the Hilbert function
in each degree is the sum of the dimensions of the irreducible
representations weighted by their multiplicities. The degree controls
only a leading asymptotic of this sum, with \(X\) fixed. An occurrence
obstruction concerns whether a particular representation is present.
B\"urgisser, Ikenmeyer and Panova \cite{ctxBIP} exclude the proposed
occurrence strategy in the permanent--determinant setting for the sizes
considered there. The uniform multiplicity comparisons in
\cite{ctxGanzMult} deal with the finer numerical question of comparing
entire multiplicities at suitable padding. None of these numerical
comparisons identifies the embedded subspaces of polynomials with the
specified representation type. Our arguments will instead impose
coefficient equations in a particular coordinate system.

\subsection{What information derivatives supply}

There are two natural reasons to differentiate a determinant in this
subject. At a smooth zero, the second fundamental form can obstruct a
determinantal representation. This is the setting of the
Mignon--Ressayre Hessian bound \cite{ctxMR}, and is related to the
projective-dual approach to limits in \cite{LMR}.
 At a matrix where
the determinant is nonzero the normalized logarithm is available. The
negative of its second derivative at the identity gives the trace
pairing. Its third derivative, with an index raised by that pairing and
a factor of \(1/2\), gives the symmetrized product of matrices. This
links the problem to classical Jordan algebra theory \cite{Jacobson}.
For a differential-geometric counterpart, Hildebrand \cite{ctxHil}
relates real Hessian potentials with parallel third derivatives to
metrized Jordan algebras.

The distinction between these two base points has an elementary
manifestation. For \(k\ge2\), the ordinary Hessian of \(\det_k\) at \(I\)
is
\[
  (X,Y)\longmapsto
       \operatorname{tr}(X)\operatorname{tr}(Y)-\operatorname{tr}(XY).
\]
It is nondegenerate on the traceless summand, which is orthogonal to
the scalar line. Its value on \((I,I)\) is \(k(k-1)\). By congruence this
leaves substantial freedom at order two. At order three the recovery
of multiplication changes the problem. The Taylor image \(J_j\) for
\(j\ge3\) is birational to the original orbit closure by the regular
reconstruction on the open chart proved below. Thus the order dependence
of \(\deg J_j\) is a variation of the degree of embeddings on a common
dense open set. The dimension alone cannot account for it.

In order to use the trace calculation in the presence of nilpotents,
one needs a regular identity on the chart of the reduced closure.
Equality of pointwise formulas on a dense orbit gives precisely such
an identity after the relevant denominators have been inverted. It
then remains valid under base change to a nonreduced parameter scheme.
By contrast, proving equality of the sets of complex points only after
cutting by the desired equations would lose the very information about
multiplicities that is needed. This is why the order of reconstruction
and restriction enters the scheme argument.

\subsection{What is universal about these sections?}

There is a simple model for quadratic schemes that helps identify the
content of the determinant result. Take the affine cone of symmetric
matrices of rank at most one of size \(N+1\), with entries \(m_{ij}\)
indexed from zero. On \(m_{00}=1\) its equations give
\[
              m_{ij}=m_{0i}m_{0j}\qquad(1\le i,j\le N).
\]
Indeed the displayed equations are restrictions of minors. Substitution
in the opposite direction gives an actual rank-one matrix, proving
equality of the restricted ideals even starting with the ideal of the
reduced cone. Every quadratic equation on the first row is now linear
in the entries. One can cut out the zeros of a list of quadratics
without changing the ambient matrix size as the list grows. In this
model all products of the variables are already visible in the chosen
coordinates.

For a different family of ambient varieties, the unit tensor construction
\cite{ctxGanzUnit} realizes arbitrary affine schemes as linear sections
with intersection in the smooth locus. The five-slice theorem
\cite{ctxGanzFive} retains circuit ideals in a small tensor format.
In particular, the determinant result of
\cite[Appendix~A.4]{ctxGanzFive} already gives scheme-theoretic linear
sections of \(Z_k\) for division-free circuits of size \(s\) with
\(k=O(s)\), counting inputs, gates and outputs. It also gives a section
of a low-degree border determinantal complexity locus. Thus even for the
determinant, existence of universal sections without a size constraint
is a prior result.

The quantitative question here is how many independent variables can be
provided with \emph{all} their quadratic products at once. The new
construction does this using fourth-order Taylor observations of the
original determinant, for \(N\) of order \(k^4\). The scale is forced
up to constants by taking the empty list of equations. Realizing
\(\mathbb A^N\) inside \(Z_k\) requires \(N\le\dim Z_k\le k^4\).
Another way to see the cost of recording the products is to consider a
single parameterization on which all quadratic functions are to be
affine readings. The affine functions on the target must then have
dimension at least
\[
                   1+N+\binom{N+1}{2}.
\]
This lower bound applies specifically to simultaneous linear readout.
Taylor data of order at most three supply at most
\(\binom{k^2+3}{3}=O(k^6)\) scalar coordinates. They cannot provide all
these readings for \(N\) of order \(k^4\), even with the addition of a
constant. The fourth order is therefore minimal for this particular
simultaneous construction. This argument imposes no such obstruction
on a parametrization chosen anew for each list of equations.

For a division-free circuit, a variable for each gate and one quadratic
or linear relation for its value suffice. Substitution in circuit order
eliminates every auxiliary variable in the coordinate ring. Thus for the
ordinary circuit-scheme application the scale in matrix size changes
from \(O(s)\) to \(O(s^{1/4})\). This comparison concerns matrix order.
The time to write a list of constraints still depends on the length of
the list, and the entire dense coefficient vector of a degree-\(k\)
form on \(k^2\) variables can be very large.

\subsection{Images, hidden choices and recognition}

For clarity, three different questions about linear operations on
polynomials can be distinguished. In the affine projection problem of
Kayal \cite{ctxKayal}, one substitutes affine functions for variables
of a polynomial. The equivalence problem for determinants studied by
Garg, Gupta, Kayal and Saha \cite{ctxGGKS} asks for an invertible change
of variables. Here a linear observation acts on the coefficient vector
\emph{after} substitution. A closer counterpart for this operation is
border completion, where a limit of observable data is allowed even if
the missing entries diverge. See the generalized matrix completion
problem of Bl\"aser, Ikenmeyer, Jindal and Lysikov \cite{ctxBJIL}.

For a toy example of the relevant closure issue consider the graph with
coordinates \((a,b,c)\) given by \(c=ab\). Its projection to \((a,c)\)
contains every pair with \(a\ne0\), but on \(a=0\) contains only the
origin. In the closed image the entire line \(a=0\) occurs. Even an
exact scheme description before projection would miss this change if
one simply solved for a finite \(b\) at the prescribed observations.

There is a useful earlier example of a product over hidden choices.
The second statement of \cite[Appendix~A.4]{ctxGanzFive} realizes
the principal ideal of
\[
                  \prod_{\beta\in\{0,1\}^m}(T-g(x,\beta))
\]
as a section for circuit outputs with pairwise distinct branch
polynomials. Take \(g(x,\beta)=\sum_i(2\beta_i-1)x_i\). The coefficients
of the independent variables distinguish the branches. At a point
\((w,t)\) each vanishing linear factor has order one, so the order of
the product is
\[
               \#\{\beta:\textstyle\sum_i(2\beta_i-1)w_i=t\}.
\]
For \(t=2B-\sum_i w_i\) this already counts subsets of weight \(B\).
The order is also the hypersurface multiplicity at a point of this
section, by taking the lowest homogeneous part of the equation in
local coordinates.

There are two distinctions to keep in view when comparing such an
example with observed varieties. First, the number of variables in a
simultaneous quadratic realization determines the number of independent
choices available at fixed matrix order. Second, the multiplicity of a
section is not automatically the multiplicity of the ambient image.
For instance, a line tangent to a smooth plane conic cuts a point of
length two while the conic has multiplicity one there. A multiplicity
statement about the whole image consequently needs control of the map
in directions transverse to the chosen section. Likewise a lower
bound for the degree of every separating equation on an observed
image does not by itself give a comparable lower bound for unrestricted
arithmetic circuits. Repeated squaring in the curve example computes
the equation of degree \(2^m\) with only \(m\) multiplications.

\section{The determinant and its Taylor images}\label{dp:start}

Let $V=\Mat_k(\C)$, with identity $I$, and let $F(X)=\det X$. We work in the vector space of degree-$k$ homogeneous forms on $V$. Write $Z_k$ for the reduced closure of the orbit of $F$ under invertible linear substitutions of $V$. For geometric context on this orbit closure see \cite{LMR}. We study its behavior under a sequence of linear maps.

For $0\le j\le k$ put
\[
 \pi_j(P)=\big([t^a]P(I+tX)\big)_{a=0}^j,
 \qquad
 J_j=\overline{\pi_j(Z_k)}.
\]
All closures here are Zariski closures. In particular an element of $J_j$ is not assumed to lift to $Z_k$. Homogeneity gives
\[
 \partial_I\big([t^{a+1}]P(I+tX)\big)
     =(k-a)[t^a]P(I+tX)
       \qquad (0\le a<k),
\]
where the directional derivative acts on $X$. Hence the entries of order exactly $j$ linearly determine all lower entries. We keep the entire list to work with products of truncated series. At $j=k$ the last entry is $P(X)$ itself.

The varieties $Z_k$ and $J_j$ are irreducible cones. Degree refers to affine degree, equivalently the projective degree of the associated projectivized cone. For an affine variety $Y$, write $\delta(Y)$ for the least degree bound on a list of polynomials whose common zero set is $Y$ in the given ambient space. We allow the empty list for the entire space.

\begin{theorem}\label{dp:main}
There are absolute constants $c,C>0$ such that for all sufficiently large $k$ and simultaneously for every integer $3\le j\le k$,
\[
  j^{c k^4}\le \deg J_j\le j^{C k^4}.
\]
The second Taylor image $J_2$ is a linear space. For each $3\le j\le k$ one has
\[
 \max_{\ell}\delta\big(\overline{\ell(J_j)}\big)=\deg J_j,
\]
where the maximum ranges over linear maps to finite-dimensional vector spaces. In particular $\deg Z_k=k^{\Theta(k^4)}$.
\end{theorem}

The equality for $\delta$ follows from general properties of cones. The difficult lower bound concerns the degree of the variety before this additional projection. It would be a further conclusion to obtain the same lower bound on $\delta(Z_k)$ itself.

On an open set we recover all the coefficients of a determinant from the cubic Taylor data. We then exhibit two matrices $A,B$ such that, at the standard determinant, only the cubic data with one slot equal to $A$ or $B$ are needed. These restricted data vary linearly on a large space of substitutions. Requiring them to vary in this space cuts out an entire family by affine-linear equations, with no other components. Further readings on this section give homogeneous equations with no common zero at infinity. Counting the points cut out by translating the equations gives the degree lower bound.

\subsection{Linear sections and projections}

We give the degree arguments explicitly, using the usual projective intersection conventions of \cite{Fulton}. For a reduced affine variety $X$, set
\[
 D(X)=\sum_{C\text{ irreducible component of }X}\deg C.
\]
An affine hyperplane section with its reduced structure satisfies $D(X\cap H)\le D(X)$. Indeed each component contained in $H$ contributes at most its own degree. For each other component apply the hyperplane formula to its projective closure and discard components at infinity and multiplicities. Counting an irreducible component twice can only increase the upper bound. The same argument for a hypersurface of degree at most $b$, $b\ge1$, gives the bound $bD(X)$. In particular a finite intersection cut out on an irreducible variety by arbitrarily many linear equations has at most the degree of that variety in distinct points.

\begin{lemma}[Degree test]\label{dp:test}
Suppose $X$ is irreducible and a family $\phi:\C^N\longrightarrow X$ induces a bijection onto an affine-linear section $X\cap H$, with $N\ge1$. Suppose a collection of affine-linear functions on the ambient space restricts under $\phi$ to homogeneous polynomials of the same positive degree $r$, having no common nonzero zero. Then
\[
                        \deg X\ge r^N.
\]
\end{lemma}
\begin{proof}
Take a basis $f_1,\ldots,f_m$ of the span of these polynomials. Even an infinite list gives a finite basis. At each point of $\mathbb P^{N-1}$ the vanishing of a linear combination gives one nontrivial linear condition on its coefficients.
 Thus for $N$ combinations the incidence with a common projective zero has dimension at most
\[
                     Nm-N+(N-1)=Nm-1.
\]
Choose combinations $g_1,\dots,g_N$ outside the image of this incidence. They determine a morphism on projective $N$-space,
\[
       [z:x]\longmapsto [z^r:g_1(x):\cdots:g_N(x)].
\]
The pullback of the hyperplane bundle is $\mathcal O(r)$. A positive-dimensional fiber would contain a projective curve on which this bundle had degree zero, impossible by ampleness. The morphism is therefore finite and surjective. Its degree is $r^N$ by intersecting the pullbacks of $N$ hyperplanes. Over $\C$ the general fiber has that many distinct points by separability, and above the affine chart $z\ne0$ all preimages are affine. Choosing such a fiber amounts to imposing $N$ further affine-linear equations on $X\cap H$. The section bound proves the lemma.
\end{proof}

The use of a genuine section is essential. A subvariety of a linear space can have arbitrarily large degree. Even an affine-linear inverse to a parametrization of that subvariety need not give any lower bound for the degree of the containing space.

\begin{lemma}[Projection bounds]\label{dp:proj}
Let $X$ be an irreducible affine variety and $Y$ the closure of its image under a polynomial map of degree at most $b$, with $b\ge1$. Then
\[
                  \delta(Y)\le \deg Y\le b^{\dim Y}\deg X.
\]
If $X$ is a nonzero cone, then for a general linear map to a space of dimension $\dim X+1$ one has $\delta(Y)=\deg Y=\deg X$.
\end{lemma}
\begin{proof}
Write $s=\dim Y$. Cut $Y$ by $s$ general affine hyperplanes. The resulting $\deg Y$ distinct points lie in the dense open set of the actual image where the fibers have dimension $\dim X-s$. Pulling back the equations gives an intersection of total component degree at most $b^s\deg X$.
 Each fiber accounts for at least one component, since a component maps into a finite set and has irreducible image. This gives the second inequality.

For the first inequality let $p\notin Y$ and take the projective closure of $Y$ in $\mathbb P^m$. A general $(m-s-1)$-plane through $p$ misses this closure. Indeed containing one further fixed point imposes $s+1$ conditions on such planes, and the further point varies in dimension $s$. Use a hyperplane of the chosen plane missing $p$ as center of projection to $\mathbb P^{s+1}$, with the identity projection allowed when $m=s+1$. The projection is finite on the closure by the hyperplane bundle argument in Lemma~\ref{dp:test}. Its image is a hypersurface avoiding the projection of $p$. Its degree times the degree of the finite map equals $\deg Y$, by pulling back general hyperplanes. Pulling back the hypersurface equation gives a separating polynomial of degree at most $\deg Y$. Taking a basis of the span of these polynomials gives a finite list.

Finally write $d=\dim\mathbb P(X)$. A general linear projection to $\mathbb P^{d+1}$ has center missing $\mathbb P(X)$. For each pair of distinct points, the condition that their images agree imposes $d+1$ conditions on the linear map. This follows from the rank-one condition on two nonzero images of independent vectors. Hence over a general map the locus of such pairs has dimension at most $2d-(d+1)=d-1$. The finite map is generically one-to-one, and has degree one in characteristic zero. The image hypersurface has degree $\deg X$. Its affine cone is the linear image in the assertion, and its irreducible defining equation divides every vanishing polynomial.
\end{proof}

\subsection{The upper bound and the second Taylor image}

Write an orbit element as $P=F\circ T$. On the dense open set where $T(I)$ is invertible, put
\[
        c=\det(T(I)),\qquad R(X)=T(I)^{-1}T(X).
\]
Then $R(I)=I$ and $P(I+X)=c\det(I+R(X))$.
 Conversely every invertible $R$ with $R(I)=I$ and every $c\ne0$ give such a representation by multiplying $R(X)$ on the left by a fixed matrix of determinant $c$. Thus $J_j$ is parametrized densely by an affine space of dimension $k^4-k^2+1$. Truncation at order $j$ gives polynomials in the parameters of degree at most $j+1$. Lemma~\ref{dp:proj} gives
\[
             \deg J_j\le(j+1)^{k^4-k^2+1}.
\]
For the full orbit closure the original substitution parameters give $\deg Z_k\le k^{k^4}$. Normalization is useful when $j$ is small compared with $k$.

For order two the Hessian determines the jet by homogeneity. With $\tr$ denoting ordinary matrix trace, the Hessian of the determinant at the identity is
\[
               H_0'(X,Y)=\tr(X)\tr(Y)-\tr(XY).
\]
It is nondegenerate for $k\ge2$, as one sees by decomposing $V$ into the line of $I$ and the traceless subspace. Moreover $H_0'(I,I)=k(k-1)$. Given any nondegenerate symmetric pairing $B'$ with $B'(I,I)\ne0$, choose $c$ so that $cH_0'(I,I)=B'(I,I)$. Over $\C$ the two orthogonal complements of $I$ for $cH_0'$ and $B'$ are isometric. Extending an isometry by the identity on $I$ gives an invertible unital $R$ with
\[
                     B'(X,Y)=cH_0'(R(X),R(Y)).
\]
Thus a dense open set of the full space of symmetric pairings occurs. This proves that $J_2$ is a linear space.

\section{Reconstruction and rigidity at the unit}\label{dp:unit}

We now show how to use the nonlinearity that appears at order three. The product determined by the third logarithmic derivative is the symmetrized matrix product on the orbit. We use standard Jordan algebra terminology as in \cite{Jacobson}, but verify the required identities directly.

\subsection{A regular inverse on an open set}

For a Taylor series with value $c\ne0$ at $I$, set
\[
 g(X)=\log\big(P(I+X)/c\big),\qquad
 \tau=Dg(0),\qquad H=-D^2g(0).
\]
The logarithm is formal, truncated to the available order. For data in $J_j$ the notation $P(I+X)$ in this definition refers just to the given series through order $j$. Denote by $\mathcal U$ the open condition $c\det H\ne0$, interpreted after $c$ is inverted. For $j\ge3$ define on this open set
\begin{equation}\label{dp:product}
 H(L_XY,Z)=\tfrac12 D^3g(0)[X,Y,Z],\qquad X\circ Y=L_XY.
\end{equation}
The symmetry of the right hand side gives commutativity of the product. Write $X^{\circ1}=X$ and $X^{\circ(a+1)}=X\circ X^{\circ a}$.

\begin{lemma}[Regular reconstruction]\label{dp:recover}
For $3\le j\le k$, the restriction of $\pi_j$ is an isomorphism from the open part $\mathcal U$ of $Z_k$ onto the open part $\mathcal U$ of $J_j$. Its inverse gives the polynomial in translated coordinates by
\begin{equation}\label{dp:exp}
 P(I+X)=c\left[\exp\left(
   \sum_{a=1}^k\frac{(-1)^{a+1}}{a}\tau(X^{\circ a})
                        \right)\right]_{\le k}.
\end{equation}
On this open part $L_I=1$, and if $J=[L_X,L_Y]$ then
\begin{equation}\label{dp:der}
                       [J,L_C]=L_{JC}
\end{equation}
for all $X,Y,C$. These identities hold over every commutative complex algebra when $c$ and $\det H$ are units.
\end{lemma}

\begin{proof}
On the dense orbit normalize as above. The elementary identity
\[
       \log\det(I+tU)=\sum_{a\ge1}
       \frac{(-1)^{a+1}}{a}t^a\tr(U^a)
\]
follows by differentiating in $t$, using the inverse series of $I+tU$, and matching constant terms. It gives $\tau(X)=\tr(R(X))$ and $H(X,Y)=\tr(R(X)R(Y))$. Polarizing the third term gives
\[
 \tfrac12 D^3g(0)[X,Y,Z]
    =\tfrac12\tr\big((R(X)R(Y)+R(Y)R(X))R(Z)\big).
\]
Thus $R$ identifies $L_X$ with the operator $L^0_{R(X)}$ for the standard product
\[
                          L_U^0V'=(UV'+V'U)/2.
\]
Transporting successive powers gives \eqref{dp:exp}. The elementary matrix identity
\[
  4[L^0_U,L^0_{V'}](Y)=[[U,V'],Y]
\]
shows that the operator on the left is a derivation, since the ordinary commutator is a derivation of matrix multiplication and hence of its symmetrization. The equation for a derivation of the latter product is precisely \eqref{dp:der}.

All expressions involved are regular functions on the indicated open sets. The image of the orbit with nonzero value at the base point is dense in the open part of $J_j$. There, the series in \eqref{dp:exp}, translated back, is homogeneous of degree $k$, belongs to $Z_k$, and has the original jet. Each of these conditions is a list of regular identities, so it continues to hold throughout the open part of the reduced $J_j$. The composite in the other order agrees with the identity on the dense open orbit of the chart in $Z_k$ and hence everywhere on the chart. The assertion for the operators follows by the same regular identity argument. These equalities in localized coordinate rings may be evaluated in arbitrary commutative complex algebras, including those with nilpotents.
\end{proof}

\subsection{Two fixed multiplications}

Use cyclic subscripts from $1$ to $k$, and write $E_{ij}$ for the matrix units. For $k\ge5$ put
\[
 A=\sum_i E_{i,i+1},\qquad
 B=\sum_i b_i E_{i+1,i}+A^2,\qquad
 b_i-b_{i-1}=2^i-\frac1k\sum_{a=1}^k2^a.
\]
The prescribed differences sum to zero, so one may use rational $b_i$ obtained by successive summation, starting with $b_0=b_k=0$. The commutator $D=[A,B]$ is diagonal, with $D_{ii}=b_i-b_{i-1}$. All its ordered differences $D_{ii}-D_{jj}$ for $i\ne j$ are distinct and nonzero. Indeed the sign of $2^i-2^j$ determines the order, its $2$-adic valuation determines the smaller index and the magnitude then determines the larger one.

\begin{proposition}[Two-direction rigidity]\label{dp:rigidity}
If a point in the chart of Lemma~\ref{dp:recover} has the same $c,\tau,H,L_A,L_B$ as $F$, it is the standard determinant or its jet, respectively. The assertion also holds for points over commutative complex algebras.
\end{proposition}
\begin{proof}
Let $\mathcal E$ be the complex linear space of constant matrices $C$ for which $L_C=L_C^0$ at the point under consideration. It contains $I,A,B$. For each $U,V'\in\mathcal E$, equation \eqref{dp:der} shows that
\[
  4[L_U,L_{V'}]=\operatorname{ad}_{[U,V']},
  \qquad \operatorname{ad}_M(C)=[M,C],
\]
is a derivation for both the product at the point and the standard product. Every simultaneous derivation which acts by a constant matrix on $V$ preserves $\mathcal E$. In fact, for $C\in\mathcal E$ the commutator of such a derivation with $L_C$ equals its commutator with $L_C^0$.

Apply this with $U=A,V'=B$. The endomorphism $\operatorname{ad}_D$ has distinct eigenvalues on the individual off-diagonal units and eigenvalue zero on the diagonal. A polynomial in that endomorphism can isolate the coefficient of any specified off-diagonal unit. Applied to $A$ and to $B$, these operations show that
\[
                  E_{i,i+1}, E_{i,i+2}\in\mathcal E\quad\text{for all }i.
\]
For the second assertion we use that cyclic shifts of lengths $-1$ and $2$ have disjoint supports.

It follows that the ordinary inner derivations for $E_{i,i+2}$ and $E_{i,i+3}$ preserve $\mathcal E$. Indeed the corresponding units occur as commutators of consecutive steps of lengths $1,1$ and $1,2$, respectively. The directed graph on the cyclic index set with steps two and three is strongly connected. Negative steps can be expressed by positive repetitions modulo $k$, and two and three generate the group. Along a simple directed path, iterated brackets of its edge units yield its endpoint unit. Since $[\operatorname{ad}_C,\operatorname{ad}_{C'}]=\operatorname{ad}_{[C,C']}$, the inner derivations of all off-diagonal units preserve $\mathcal E$. Opposite units give the same assertion for diagonal differences.

For completeness, starting with $E_{12}\in\mathcal E$ we obtain $E_{11}-E_{22}$ up to sign by commutation with $E_{21}$. Commuting this diagonal difference with arbitrary units gives all off-diagonal units incident to $1$ or $2$. Taking brackets via index $1$ gives every other off-diagonal unit. Then all diagonal differences belong to $\mathcal E$, and $I$ completes the span. Thus $\mathcal E=V$, and \eqref{dp:exp} finishes the proof. All interpolations use only constant complex coefficients, so the argument also works over the base rings in the assertion.
\end{proof}

\subsection{Affine-linear sections obtained from skew maps}

Use the trace pairing $\langle X,Y\rangle=\tr(XY)$. Let $W$ be a totally isotropic subspace for this pairing satisfying
\begin{equation}\label{dp:WW}
             \tr(CUV')=0\quad
              (C=A,B,\quad U,V'\in W).
\end{equation}
Let $\mathcal S$ be a linear space of endomorphisms $S$ of $V$, all skew for the trace pairing, with image in $W$, vanishing on $W$ and killing $I,A,B$. Then
\[
                     R_S=1+S,\qquad R_S^{-1}=1-S
\]
are trace-pairing isometries. In fact $S^2=0$, the linear cross terms in the pairing cancel by skewness, and the remaining quadratic term is zero by isotropy. Since $R_S$ fixes $I$, it also preserves trace.

\begin{proposition}\label{dp:shear}
For $3\le j\le k$, the map
\[
                S\longmapsto \pi_j(F\circ R_S)
\]
identifies $\mathcal S$ with an affine-linear section of $J_j$. Its inverse is affine-linear in the jet entries. The section can be imposed using only data of order at most three, and the equality is scheme-theoretic.
\end{proposition}
\begin{proof}
First fix the value and the derivatives through order two at their standard values. This is an affine-linear condition which holds throughout the displayed family by the isometry properties. On this affine space the third logarithmic derivatives are affine-linear in the jet entries, since all lower terms are fixed. For $C=A,B$ the third logarithmic derivative with first argument $C$ of the member indexed by $S$ is
\[
   (X,Y)\longmapsto
   \tr\big(C(R_S(X)R_S(Y)+R_S(Y)R_S(X))\big).
\]
Here $R_S(C)=C$. The quadratic terms in $S$ vanish by \eqref{dp:WW}. Thus the two bilinear forms together define an affine-linear map $\Psi$ on $\mathcal S$.

We claim that $\Psi$ is injective. By affine linearity it suffices to check that $\Psi(S)=\Psi(0)$ implies $S=0$. In that case Proposition~\ref{dp:rigidity} gives $F\circ R_S=F$. Formula \eqref{dp:product} then makes $R_S$ an automorphism of the standard Jordan product. It fixes $A,B$, so commutes with $L_A^0,L_B^0$ and hence with $\operatorname{ad}_D$. Interpolating in the latter operator on $A$ shows that $R_S$ fixes every $E_{i,i+1}$. Jordan products along simple paths around the cycle yield nonzero multiples of all off-diagonal units. Products of opposite units give diagonal pair sums up to scalar, spanning the full diagonal when $k\ge3$. This forces $R_S=1$, as claimed.

Require the two bilinear forms to lie in the affine image of $\Psi$. This gives affine-linear conditions on the slice with the lower derivatives fixed. The inverse of $\Psi$ on its image recovers $S$ by affine-linear functions. Lift any point satisfying the conditions by Lemma~\ref{dp:recover} and call the resulting form $P$. Substitution by $1-S$ preserves the value and first two derivatives at $I$, and carries the two specified third logarithmic derivatives into the standard ones. Indeed, the two first slots $A,B$ remain fixed, while the other slots are acted on by the inverse of $R_S$. Hence $P\circ(1-S)=F$ by Proposition~\ref{dp:rigidity}.

This argument may be made in the coordinate ring of the intersection itself. The recovered $S$ has entries in that ring, and $1-S$ is invertible there. The action preserves $Z_k$ over this base ring, since stability gives a morphism $\GL(V)\times Z_k\to Z_k$ over $\C$, which can be evaluated over any complex algebra. Thus the recovered point agrees with the parametrization even on nilpotents. Conversely the parametrization satisfies all the imposed equations. These are mutually inverse morphisms.
\end{proof}

\section{Large finite sections at each Taylor order}\label{dp:large}

We use Proposition~\ref{dp:shear} twice. For order at least four the image space $W$ will have zero matrix products. The cubic data then vary affinely on the section. To treat the cubic image itself, we allow nonzero products in $W$, with the weaker property \eqref{dp:WW}. This changes which coefficient readings produce a finite map.

\subsection{Blocks and adjoints}

Take $k\ge70$, and put $h=\lfloor k/10\rfloor$. Choose seven disjoint consecutive blocks of indices of size $h$, leaving at least three unused indices in each gap, including the gap around the end of the cycle. This is possible since $7h+21\le k$. Denote the corresponding coordinate spaces by $V_1,\ldots,V_7$ and write
\[
                 U_{ab}=\operatorname{Hom}(V_b,V_a)
\]
for the associated matrix blocks, extended by zero on the remaining coordinates. The trace pairing pairs $U_{ab}$ perfectly with $U_{ba}$ and trivially with all other blocks. Moreover $U_{ab}U_{cd}=0$ unless $b=c$. All blocks with $a\ne b$ are absent from the supports of $I,A,B$ because of the gaps and the offsets of those matrices.

For a linear map $L:U_{ab}\to U_{cd}$ we use its trace adjoint $L^*:U_{dc}\to U_{ba}$. Thus
\[
             \tr((Lp)z)=\tr(p(L^*z)),
             \qquad p\in U_{ab},\quad z\in U_{dc}.
\]
Using $L$ and $-L^*$ on the two indicated domain blocks, and zero elsewhere, gives a skew operator whenever the four blocks are distinct. The negative adjoint is important to keep the first two orders fixed. The next calculation measures its contribution to higher orders.

\subsection{A subspace avoiding small ranks}

We recall the minimum-rank subspace bound of \cite{CMW} in matrix notation. We include the dimension proof since the scale of this subspace determines the exponent in the degree estimate.

\begin{lemma}\label{dp:rank}
For $2\le r\le h$ there is a linear subspace $\mathcal M$ of the $h$ by $h$ matrices of dimension $(h-r+1)^2$ all of whose nonzero elements have rank at least $r$.
\end{lemma}
\begin{proof}
The rank-$s$ stratum has dimension $2s(h-s)+s^2$, by choosing image and kernel and an isomorphism of the quotient by the kernel to the image. These dimensions increase up to $s=h$. The rank-below-$r$ locus consequently has codimension $(h-r+1)^2$. For a cone of codimension $c$ in a vector space of dimension $m$, a general vector subspace of dimension $c$ avoids the cone away from zero. Indeed the corresponding projective dimensions sum to $(c-1)+(m-c-1)=m-2$. This proves the assertion.
\end{proof}

\subsection{Orders four through the degree}

Choose
\[
          W=U_{12}\oplus U_{34},\qquad
          r=\min\{\lfloor j/2\rfloor,\lfloor h/2\rfloor\},
               \qquad 4\le j\le k.
\]
Here $r\ge2$. Let $\mathcal M\subset U_{34}$ be as in Lemma~\ref{dp:rank}, and take all maps $L:U_{21}\to\mathcal M$. Form $S$ by letting it act as $L$ on $U_{21}$ and as $-L^*$ on $U_{43}$, where $L$ is viewed as a map to all of $U_{34}$ for the adjoint. It is zero on every other matrix unit. The conditions of Proposition~\ref{dp:shear} hold, since $WW=0$ and the two input blocks avoid $I,A,B$. This gives a section with parameter count
\begin{equation}\label{dp:N}
                      N=h^2(h-r+1)^2.
\end{equation}

Use a matrix unit $p\in U_{21}$ and an arbitrary $z\in U_{43}$. Write $M=Lp$. We read the coefficient of $u^rv^r$ in
\[
              (F\circ R_S)(I+up+vz).
\]
This is a linear function of the jet, since $2r\le j$. On the first two blocks and then the next two, the transformed matrix has the respective diagonal summands
\[
           \begin{pmatrix}1&-vL^*z\\up&1\end{pmatrix},
               \qquad
           \begin{pmatrix}1&uM\\vz&1\end{pmatrix}.
\]
The remaining summand is the identity. Block elimination and the rank-at-most-one property of $p(L^*z)$ give
\begin{align}
 (F\circ R_S)(I+up+vz)
 &=\det(1+uvp(L^*z))\det(1-uvMz)\notag\\
 &=\big(1+uv\tr(Mz)\big)\det(1-uvMz). \label{dp:pair}
\end{align}
The term of degree one in $uv$ cancels. This is the local expression of the constant second jet. To see that the coefficient of degree $r$ is useful, let $e_a$ denote the sum of the principal minors of size $a$, with $e_0=1$. The coefficient in question is
\[
                  (-1)^r\big(e_r(Mz)-e_1(Mz)e_{r-1}(Mz)\big).
\]
It is homogeneous of degree $r$ in $S$. For example, when $r=2$ it is
\[
            -\tfrac12\left(\tr(Mz)^2+\tr((Mz)^2)\right),
\]
where the first square is the square of a scalar.

For each nonzero $S$ there is a unit $p$ with $Lp\ne0$. By the choice of $\mathcal M$, the image of $M$ contains an $r$-plane $E$. Take $z$ equal to a linear right inverse to $M$ on $E$ and zero on a chosen complement of $E$.
 Then $Mz$ is a rank-$r$ projection. Equation~\eqref{dp:pair} becomes
\[
                    (1+ruv)(1-uv)^r,
\]
whose coefficient of $u^rv^r$ is $(-1)^r(1-r^2)\ne0$. Thus the full system of readings has no common nonzero zero. The dependence of this particular $z$ on $S$ causes no uniformity problem. All $z$ are allowed in the linear system before choosing the finite list in Lemma~\ref{dp:test}. Equivalently one can take coefficients in the entries of a symbolic $z$, since the displayed expression is polynomial in those entries.

We have proved the explicit bound
\begin{equation}\label{dp:high}
                        \deg J_j\ge r^{h^2(h-r+1)^2}.
\end{equation}
In particular the choice of a minimum-rank target for each matrix unit in the domain costs only a constant fraction of the space of all linear maps. Even when $j$ is close to $k$, this leaves enough independent parameters for an exponent of order $k^4$.

\subsection{The cubic image}

The coefficient in \eqref{dp:pair} used for the lower bound has order at least four. To obtain a quadratic expression in the parameters already at order three, use the different choice
\[
               W=U_{12}\oplus U_{23}\oplus U_{45}\oplus U_{67}.
\]
The only possible nonzero products in $WW$ belong to $U_{13}$. This is traceless and orthogonal to $A$ and $B$. Hence $W$ is totally isotropic and satisfies \eqref{dp:WW}. Take arbitrary maps
\[
          L:U_{54}\longrightarrow U_{12},\qquad
          M:U_{76}\longrightarrow U_{23}.
\]
Use $L,M$ on their domains, $-L^*,-M^*$ on $U_{21},U_{32}$ respectively, and zero on the remaining units. This defines $S$ with image in $W$ and vanishing on $W$, and the paired parameters have dimension $2h^4$.

For $p\in U_{54}, q\in U_{76}, z\in U_{31}$ we have the linear reading
\begin{equation}\label{dp:cycle}
     [uvw](F\circ R_S)(I+up+vq+wz)=\tr((Lp)(Mq)z).
\end{equation}
Indeed $R_S$ sends the three directions to $p+Lp,q+Mq,z$. They are traceless, so the mixed cubic term of the determinant equals the mixed cubic term of the logarithm. In the expansion of one third of the cubic trace, neither $p$ nor $q$ can contribute to a closed product. The three cyclic orders of $(Lp)(Mq)z$ have equal trace and all three reversed orders are zero. This proves the formula with its normalization.

We must exclude common zeros of \eqref{dp:cycle}. The whole parameter space would not work, since $L=0$ allows arbitrary $M$. However, the bad set has large codimension. By nondegeneracy of the trace pairing, its equations say that
\[
               (Lp)(Mq)=0\qquad\text{for all }p,q.
\]
Define the intermediate subspace
\[
                  E=\sum_{q\in U_{76}}\operatorname{im}(Mq)
                        \ \subseteq\ V_2.
\]
Let $a=\dim E$. Every $Lp$ must kill $E$, while every $Mq$ has image in $E$. For fixed $E$ the choices are therefore contained in
\[
 \operatorname{Hom}\big(U_{54},\operatorname{Hom}(V_2/E,V_1)\big)
 \oplus
 \operatorname{Hom}\big(U_{76},\operatorname{Hom}(V_3,E)\big).
\]
The dimension is $h^2(h(h-a)+ha)=h^4$. Varying $E$ adds at most $a(h-a)$ parameters. Taking the finite union over $0\le a\le h$ gives the upper bound $h^4+h^2/4$ on the dimension of the bad cone.

A general linear subspace of dimension $\lfloor h^4/2\rfloor$ avoids this cone away from zero by the same projective dimension argument as in Lemma~\ref{dp:rank}. Apply Proposition~\ref{dp:shear} directly to this smaller space. In particular the additional restrictions on $(L,M)$ are indeed affine-linear constraints on the jets. The readings \eqref{dp:cycle} are quadratic on this section and have no common projective zero there. Lemma~\ref{dp:test} proves
\begin{equation}\label{dp:third}
                         \deg J_3\ge 2^{\lfloor h^4/2\rfloor}.
\end{equation}

\subsection{Uniformity and the degree of the orbit closure}

\begin{proof}[Proof of Theorem~\ref{dp:main}]
The parametrization and Hessian argument give the upper bound and the second-order statement. Equation~\eqref{dp:third} gives the desired third-order lower bound. For $4\le j\le k$, the exponent in \eqref{dp:high} is at least $h^4/4$, and $h\ge k/12$ for $k\ge70$. The integer $r$ is at least $2$ and at least $j/36$. Hence $\log r$ is bounded below by an absolute positive multiple of $\log j$ throughout the range. For instance if $j\ge36^2$ use $r\ge\sqrt{j}$ and otherwise use $\log r\ge\log2$. This proves the uniform estimate. The assertion for $\delta$ follows from Lemma~\ref{dp:proj}, and $J_k$ is linearly isomorphic to $Z_k$.
\end{proof}

This transition has two aspects. All the images from order three on are isomorphic on the same nonempty open chart by Lemma~\ref{dp:recover}. Yet their degrees can grow on different logarithmic scales. In particular
\[
   \frac{\log\deg J_k}{\log\deg J_3}=\Theta(\log k).
\]
Higher derivatives add no information for exact reconstruction on the chart. They change which polynomial functions of the chart parameters can be imposed by linear equations.

\section{Quadratic schemes in fourth-order sections}\label{qp:sections}

A large degree can result from many isolated solutions of a specially
chosen system.  We now ask for the freedom to specify the system.
For this purpose we will retain every mixed product of two parameters.
The construction also retains the parameter coordinates themselves.
Consequently a change of equations on the parameter space becomes a
change of linear equations in the space of forms.

Write $V=\operatorname{Mat}_k(\mathbb C)$, $F(X)=\det X$, and denote the
reduced orbit closure by $Z_k$.  Put
\[
              l=\lfloor k/8\rfloor,\qquad N=l^4 .
\]
Write $j_bG$ for the list of Taylor terms of $G$ at $I$ of orders $0$
through $b$. The notation $[s_1\cdots s_b]$ denotes coefficient
extraction in independent indeterminates. For instance,
\[
 [s_1s_2s_3]G(I+s_1X_1+s_2X_2+s_3X_3)
       = D^3G(I)[X_1,X_2,X_3].
\]
We retain the indeterminates even when some numerical indices in
the construction coincide.

\begin{theorem}\label{qp:quadratic}
Let $k\ge 8$. There is a fixed affine-linear subspace $\mathcal L$ of
third-order data such that the scheme
\[
               Z_k\cap j_3^{-1}(\mathcal L)
\]
is isomorphic to $\mathbb A^N$. The inverse coordinates on this
section are linear in the third jet. The restrictions of linear
functions of the fourth jet contain all polynomials of degree at
most two in these coordinates. In fact their space is exactly the
space of such polynomials.

Consequently, for every list of polynomials $q_\nu$ of degrees at
most two in $N$ variables there is an affine-linear section of $Z_k$
isomorphic to
\[
        \operatorname{Spec}\big(\mathbb C[x_1,\ldots,x_N]/(q_\nu)_\nu\big).
\]
Only linear constraints on Taylor data through order four are needed.
The inclusion of the section into $Z_k$ factors through the orbit.
The same assertions hold in the closure of the order-$b$ Taylor image
for every $4\le b\le k$, with the inclusion factoring through the image
of the orbit.
\end{theorem}

The dimension count explains the choice of scale. The zero list asks
for an affine space of dimension $N$. Any scheme admitting such a
section must have dimension at least $N$. The parameter space of
linear substitutions on $V$ has dimension $k^4$. Even permitting
arbitrary linear constraints on all coefficients cannot improve the
order of growth in this formulation.

\subsection{Fourth-order reconstruction and base change}

We first isolate a consequence of the reconstruction formula of
Lemma~\ref{dp:recover}. This consequence will also apply to two
other matrix spaces below. Consider a homogeneous polynomial $F$ of
degree $d\ge 4$ on a vector space with a distinguished point $I$ and
$F(I)=1$. In the following calculation assume the orbit admits
normalized matrix coordinates with log expansion
\begin{equation}\label{qp:log}
 \log\frac{G(I+X)}{G(I)}
  =\lambda\sum_{i\ge1}\frac{(-1)^{i+1}}{i}
                   \operatorname{tr}((RX)^i),
\end{equation}
whenever $G(I)\ne0$. Here $R$ is a unital linear isomorphism onto a
space of matrices containing $I$, closed under symmetrized product,
and with nondegenerate trace pairing. The scalar $\lambda$ is fixed
and nonzero. The logarithm is a formal series at zero. For the
ordinary determinant, if $G(X)=\det(LX)$ we have
$RX=L(I)^{-1}L(X)$ and $\lambda=1$.

\begin{lemma}\label{qp:chart}
Let $g$ denote the formal logarithm on the left of
\eqref{qp:log}, let $\tau=Dg(0)$ and let $H=-D^2g(0)$.
On the open set $G(I)\det H\ne0$ of the reduced orbit closure,
every Taylor term is a regular function of $j_3G$. The fourth term
is a polynomial of degree at most two in the cubic term, with
coefficients regular in the lower terms. These identities hold for
points over any commutative complex algebra on this open set and
also on the corresponding open sets of the closed Taylor images
through orders $b\ge 3$, for the terms available there.
\end{lemma}

\begin{proof}
Define a commutative bilinear product by
\[
 H(X\circ Y,Z)=\tfrac12 D^3g(0)[X,Y,Z].
\]
Indeed the coefficients of $g$ through order three are regular
functions of the jet where the constant term is invertible. Inverting
$H$ makes the product regular on the smaller open set. In matrix
coordinates on the orbit,
\[
 \tau(X)=\lambda\operatorname{tr}(RX),\qquad
 H(X,Y)=\lambda\operatorname{tr}((RX)(RY)), 
\]
\[
 R(X\circ Y)=\tfrac12\big((RX)(RY)+(RY)(RX)\big).
\]
The last equality follows by expanding the cubic log term, using
cyclicity of trace and nondegeneracy. With $X^{\circ 1}=X$ and
$X^{\circ(i+1)}=X\circ X^{\circ i}$, this gives
\[
 G(I+X)=G(I)\left[\exp\left(
 \sum_{i=1}^d\frac{(-1)^{i+1}}{i}\tau(X^{\circ i})
 \right)\right]_{\le d},
\]
where truncation is in $X$.

More explicitly, with $g_i$ the homogeneous term of order $i$,
\[
       g_4(X)=-\tfrac14 H(X\circ X,X\circ X).
\]
Indeed both sides equal $-\lambda\operatorname{tr}((RX)^4)/4$ on
the orbit. Thus the fourth homogeneous term of $G(I+X)/G(I)$ is
\begin{equation}\label{qp:four}
       -\tfrac14 H(X\circ X,X\circ X)
       +g_1g_3+\tfrac12 g_2^2+\tfrac12 g_1^2g_2+\tfrac1{24}g_1^4 .
\end{equation}
At fixed lower terms the coefficients of $\circ$ and $g_3$ are
affine-linear in the cubic term, as required.

All the equalities are identities of regular functions on the
indicated charts, by density and reducedness. In particular they
belong to the localized coordinate rings before any further linear
section is taken. Substitution of a point valued in a complex
algebra preserves these identities as long as the denominators are
units. For Taylor images the same density argument proves both
agreement with the available terms and membership of the
reconstructed full form in the orbit closure, the latter by substitution
into its defining ideal.
\end{proof}

One consequence will be used repeatedly. Suppose a family of orbit
elements $G_x$, with $x\in\mathbb A^m$, is given by a morphism to
the group of substitutions. Assume $j_2G_x$ is constant in the chart
of Lemma~\ref{qp:chart} and
\[
                    j_3G_x=c+Lx
\]
with $L$ injective. The affine subspace $c+\operatorname{im} L$
defines a section by equations on $j_3$ alone. Choose a linear left
inverse $B$ of $L$. In the coordinate ring of this section set
$x=B(j_3G-c)$. There the universal jet satisfies $j_3G=j_3G_x$,
and the denominators of reconstruction are fixed nonzero scalars.
Lemma~\ref{qp:chart} therefore gives $G=G_x$ in the coordinate
ring. The coordinate maps just constructed and $x\mapsto G_x$ are
mutually inverse. This argument uses no assumption on reducedness
of the section. It applies without change when $G$ denotes a truncated
jet in a closed Taylor image and equality is asserted through the
order of that jet.

\subsection{A matrix of independent shear parameters}

Split the $k$ matrix indices into a left set of size $4l$ and a
right set of size $k-4l$. Denote by $U$ the upper off-diagonal block
and by $W$ the lower off-diagonal block. Thus $U^2=W^2=0$ for matrix
multiplication, and the two blocks are in perfect duality for the
trace pairing. Use four groups $P,Q,R,S$ on each side, each of size
$l$. Distinguish sides by the symbols $L$ and $R'$ in subscripts,
so that $A_{L,i}$ and $A_{R',i}$ are distinct for every group $A$.
Any remaining indices play no role. For $A,B$ among the four groups set
\[
 u^{AB}_{ij}=E_{A_{L,i},B_{R',j}},\qquad
 w^{AB}_{ij}=E_{B_{R',j},A_{L,i}},
\]
where $E_{ab}$ has its single unit at row $a$, column $b$.
Write $u^A_p=u^{AA}_{ij}$ and $w^A_p=w^{AA}_{ij}$ for $p=(i,j)$.

Let $\mathcal I=\{1,\ldots,l\}^2$. Arrange the $N$ free coordinates
as a matrix $x=(x_{pa})_{p,a\in\mathcal I}$. Define a linear map
$K_x$ by
\begin{equation}\label{qp:shear}
\begin{aligned}
 K_x u^P_p&=\sum_a x_{pa} w^R_a,
 &K_x u^Q_p&=\sum_a x_{pa} w^S_a,\\
 K_x u^R_a&=-\sum_p x_{pa} w^P_p,
 &K_x u^S_a&=-\sum_p x_{pa} w^Q_p .
\end{aligned}
\end{equation}
On all remaining matrix units let it vanish. The map is
skew-adjoint for the trace pairing. For example the two pairings
of $K_xu^P_p$ with $u^R_a$ and of $u^P_p$ with $K_xu^R_a$
are $x_{pa}$ and $-x_{pa}$. The other nonzero pairings are given
by the same computation with $Q,S$. The image lies in $W$,
where $K_x$ vanishes, and $K_xI=0$. It follows that
\[
             T_x=1+K_x,\qquad T_x^{-1}=1-K_x
\]
are unital isometries of the trace pairing. In particular they
preserve trace, by pairing against $I$.

Set $F_x(X)=F(T_xX)$. The value, linear and quadratic terms at
$I$ are fixed by the preceding identities. For the cubic term, use
\[
          \tfrac13\operatorname{tr}((X+K_xX)^3).
\]
Two occurrences of $K_xX$ are always adjacent after cyclic rotation
in a trace of length three, so all terms of degree at least two in
$x$ vanish. Exponentiating the log series through degree three
preserves affine-linearity because its two lower terms are fixed.
Thus $j_3F_x$ is affine-linear in $x$. We next give individual
linear readings that recover every $x_{pa}$.

\subsection{Reading coordinates and products}

For $a=(i,j)$ take the three directions
\begin{equation}\label{qp:threeunits}
       u^P_p,\qquad u^{QR}_{1j},\qquad E_{R_{L,i},Q_{L,1}}.
\end{equation}
Denote by $\xi_{pa}$ the corresponding mixed cubic coefficient,
as a linear function of the jet. On $F_x$ the three directions
after transformation are traceless, so this is also the mixed
coefficient of the cubic logarithm. Only the first direction changes.
The trace of a product of matrix units is one when the column index
of each is the row index of the next, including the last and first,
and zero otherwise. Since the second direction runs from $Q_{L,1}$
to $R_{R',j}$ in this convention, the missing link must run from
$R_{R',j}$ to $R_{L,i}$. This is precisely the term $w^R_a$
with coefficient $x_{pa}$ in $K_xu^P_p$. There are three rotations,
canceling the factor $1/3$. Hence
\[
                          \xi_{pa}(F_x)=x_{pa}.
\]
In particular the affine-linear map to third jets has a specified
linear left inverse on its image.

For $a=(i,j)$ and $b=(h,t)$ use the four directions
\begin{equation}\label{qp:fourunits}
                  u^P_p,\quad u^Q_q,\quad u^{RS}_{it},\quad u^{SR}_{hj}.
\end{equation}
Define $\eta_{pa,qb}$ to be the \emph{negative} of the corresponding
mixed fourth coefficient. Each direction lies in $U$. On their
span the linear and quadratic log terms vanish, since $T_x$
preserves trace and the trace pairing. The fourth term therefore
equals $-\operatorname{tr}((T_xX)^4)/4$ on this span. For a cyclic
product to contribute, the four factors must alternate between
$U$ and $W$. The last two directions are fixed, so the first two
must both contribute their $W$ parts. There is exactly one cyclic
order of the required matrix units,
\[
 \underbrace{E_{R_{R',j},R_{L,i}}}_{w^R_a}
 \underbrace{E_{R_{L,i},S_{R',t}}}_{u^{RS}_{it}}
 \underbrace{E_{S_{R',t},S_{L,h}}}_{w^S_b}
 \underbrace{E_{S_{L,h},R_{R',j}}}_{u^{SR}_{hj}}.
\]
The four rotations cancel the denominator four. In particular
\begin{equation}\label{qp:second}
                        \eta_{pa,qb}(F_x)=x_{pa}x_{qb}.
\end{equation}
Even for $p=q$ and $a=b$ the four directions occupy different
rectangles. Computing a square never requires changing the
coefficient normalization.

\begin{proof}[Proof of Theorem~\ref{qp:quadratic}]
Take $\mathcal L$ to be the affine image of $x\mapsto j_3F_x$.
The coordinate ring argument following Lemma~\ref{qp:chart}
identifies its section with affine space. The constant function one
is the value at $I$. The functions $\xi$ and $\eta$ then give all
polynomials of degree at most two by linear combination. The reverse
inclusion follows from \eqref{qp:four}.

For each $q_\nu$ choose the resulting linear form $\widehat q_\nu$
on jets. Passing from the first section to the one with
$\widehat q_\nu=0$ amounts to quotienting its coordinate ring by
exactly $(q_\nu)_\nu$. In particular no radical is taken in this
second step. The formulas for $T_x$ and its inverse hold over this
quotient, giving a lift of the whole scheme to the group.

For an empty section one may require a nonempty ambient affine
subspace. When the linear equations on jets themselves are inconsistent,
fix $j_3G=j_3F$ and set one square reading
$\eta_{pa,pa}$ equal to one. The first constraints force $G=F$
on the chart, in contradiction with the last. The ambient
constraints are consistent. Indeed, for the four independent
directions in \eqref{qp:fourunits} choose four dual linear forms
$\alpha_i$ vanishing at $I$. Put $\rho(X)=\operatorname{tr}(X)/k$.
The degree-$k$ form
\[
                   \rho^{k-4}\alpha_1\alpha_2\alpha_3\alpha_4
\]
has zero third jet and the selected mixed fourth coefficient one.
Adding a suitable multiple to $F$ realizes the constraints in
the ambient space. The same argument works inside the linear space
of jets of homogeneous forms.
\end{proof}

\subsection{Consequences at the level of schemes}

\begin{corollary}\label{qp:length}
At the determinant itself one can cut out a scheme of length $2^N$
supported at that point, with embedding dimension $N$ and local
Hilbert series $(1+t)^N$. The same length is attainable by a reduced
section consisting entirely of orbit points.
\end{corollary}

\begin{proof}
Impose $x_i^2=0$ for every parameter, temporarily numbering them
from $1$ through $N$. The quotient has basis the squarefree
monomials, with the monomials of degree $j$ giving a basis of the
$j$th associated graded piece. Its reduced support is the point
$x=0$. Replacing the constraints by $x_i^2=1$ gives the second
claim. More generally $x_i^2=s$ over $\mathbb C[s]$ gives a finite
free family with the same basis by division by monic polynomials.
Thus the first length is also obtained in a flat limit of reduced
sections by changing only right-hand sides.
\end{proof}

\begin{corollary}\label{qp:circuit}
Consider polynomials over $\mathbb C$ in $m$ variables given as
outputs of a common division-free arithmetic circuit with $s$
binary nonscalar products, allowing arbitrary affine operations.
Their common zero scheme is an affine-linear section of the
determinant orbit closure whenever $m+s\le N$.
\end{corollary}

\begin{proof}
Order the product gates topologically and introduce one variable
$y_i$ per product. Propagating affine operations gives relations
\[
 y_i=L_i(x,y_1,\ldots,y_{i-1})M_i(x,y_1,\ldots,y_{i-1}),
 \qquad 1\le i\le s,
\]
where $L_i,M_i$ are affine-linear. The final outputs give linear
or affine equations. Before imposing the outputs, eliminating
$y_1,\ldots,y_s$ in that order identifies the resulting ring with
$\mathbb C[x_1,\ldots,x_m]$. At each step the equation is monic
linear in the new variable, so this identifies the ideals of outputs
under the isomorphism even when the quotient has nilpotents.
Set unused parameters to zero and apply Theorem~\ref{qp:quadratic}.
\end{proof}

The size bound in Corollary~\ref{qp:circuit} concerns the number of
parameters used in the construction. For a rational circuit one may
instead introduce variables for all arithmetic gates to keep the
original constants in the presentation. For any given rational
quadratic list the jet construction has polynomial bit cost in $k$
and the list length including coefficients. In fact a basis for the
affine cubic family is obtained by evaluating $j_3F_x$ at zero and
at each coordinate vector. These evaluations use traces of products
of at most three matrices and rational constants of bounded degree
in the series expansion. There are $O(k^6)$ third-order data and
$O(k^8)$ data through order four. The explicit left inverse
$\xi$ eliminates the need for any high-degree polynomial
calculation to write the linear equations defining $\mathcal L$.
The product readings are mixed coefficients of four prescribed
directions. These estimates are for Taylor coordinates. A dense
list of all coefficients of a form in $k^2$ variables of degree $k$
can be much longer.

\section{Self-adjoint matrix spaces}\label{qp:types}

We treat the determinant on symmetric matrices and the Pfaffian
on alternating matrices. The matrix sizes need no padding, and an
odd symmetric size can be used directly.

Let $\delta=1$ for symmetric matrices and $\delta=-1$ for
alternating matrices. Set $m=2n+e$, where $e\in\{0,1\}$ for
$\delta=1$ and $e=0$ for $\delta=-1$. Take the invertible matrix
\[
 J=\begin{pmatrix}0&I_n\\ \delta I_n&0\end{pmatrix}\oplus I_e.
\]
The last summand is omitted for $e=0$. For the adjoint
$X^*=J^{-1}X^{\mathsf T}J$ let
\[
 V_J=\{X:X^*=X\},\qquad
 F_J(X)=
 \begin{cases}
       \det(JX)/\det J &\delta=1,\\
       \operatorname{Pf}(JX)/\operatorname{Pf}(J)&\delta=-1.
 \end{cases}
\]
The map $X\mapsto JX$ identifies $V_J$ with the desired space of
matrices since $(JX)^{\mathsf T}=\delta JX$ there. The degree $d$
of $F_J$ is $m$ or $n$, respectively. Write $Z_J$ for the reduced
orbit closure in these coordinates and $\mathcal J_{J,b}$ for
its closed Taylor image through order $b$ at $I$. In the original
coordinates the base point is $J$.

\begin{theorem}\label{qp:mirrors}
For $n\ge8$ the assertions of Theorem~\ref{qp:quadratic}
hold for $Z_J$ and $\mathcal J_{J,b}$, $4\le b\le d$, with
$l=\lfloor n/8\rfloor$, $N=l^4$. The construction uses rational
linear coordinates and coefficient readings, and
Corollaries~\ref{qp:length} and~\ref{qp:circuit} continue to hold.
\end{theorem}

\subsection{Normalization and the trace form}

For a substitution $L\in\operatorname{GL}(V_J)$ with
$F_J(LI)\ne0$ there exists $C\in\operatorname{GL}_m$ with
$C^{\mathsf T}J(LI)C=J$, by equivalence of nondegenerate forms of
the specified symmetry type over $\mathbb C$. Put
\[
                  RX=J^{-1}C^{\mathsf T}J(LX)C .
\]
This is a unital linear isomorphism of $V_J$. Congruence by $C$
multiplies determinants by $\det(C)^2$ and Pfaffians by $\det(C)$.
The Pfaffian identity follows by taking the top exterior power
of the corresponding two-form. The scalar disappears on dividing
by the value at $I$. Thus the normalized substitution gives the
formal logarithm \eqref{qp:log} with
\[
 \lambda=1\quad(\delta=1),\qquad
 \lambda=\tfrac12\quad(\delta=-1).
\]
Indeed in the alternating case the square of the normalized
Pfaffian is the determinant, with constant term one selecting the
formal square root. Conversely, multiplying any unital substitution
by a nonzero scalar allows any prescribed nonzero value of the form,
using a $d$th root of that value.

The trace pairing on $V_J$ is nondegenerate. The adjoint is an
involution preserving the trace pairing on the whole matrix algebra,
so its two eigenspaces are orthogonal, and the full trace pairing
is nondegenerate. Ordinary matrix powers of a self-adjoint element
are self-adjoint. The space is closed under the product
$X\circ_0 Y=(XY+YX)/2$. Thus Lemma~\ref{qp:chart} applies,
including its assertion on coefficient rings. The unital
parametrization also gives the uniform upper bound
\begin{equation}\label{qp:upper}
       \deg\mathcal J_{J,b}\le(b+1)^{1+(\dim V_J)^2}.
\end{equation}
In fact the homogeneous term of order $i$ in $F_J(I+RX)$
is polynomial of degree $i$ in the entries of $R$, with one
additional scalar for the value of the form. The degree bound
follows by the affine parameter argument used for the ordinary
determinant.

\subsection{Two copies of each trace cycle}

We exhibit a copy of the matrix positions used in the proof of
Theorem~\ref{qp:quadratic}. On the first $2n$ coordinates write
a self-adjoint matrix as
\[
 \begin{pmatrix}D&U\\ W&D^{\mathsf T}\end{pmatrix},
 \qquad U^{\mathsf T}=\delta U,\qquad W^{\mathsf T}=\delta W.
\]
We initially set all entries involving the optional remaining
coordinate equal to zero. Use disjoint subsets $L_0,R_0$ of
$\{1,\ldots,n\}$ of size $4l$ each, partitioned as in
\eqref{qp:shear}. The left indices are in the first half of the
$2n$ coordinates and the right indices in the second half.

For $a\in L_0$, $b\in R_0$ the upper matrix unit is replaced by
$E_{ab}+\delta E_{ba}$ in the $U$ block and its dual lower unit
by $E_{ba}+\delta E_{ab}$ in the $W$ block. A horizontal unit
$E_{aa'}$ on the first side becomes the pair
$D=E_{aa'}$ and $D^{\mathsf T}=E_{a'a}$.
The upper and lower units now pair to two for the ordinary trace
and pair to zero unless their labels match. Define $K_x$ on these
upper units by \eqref{qp:shear} using the replacement lower units.
Extend by zero on the other independent upper entries, the entire
lower and diagonal blocks, and the subspace of all cross terms
and entries involving the optional coordinate. These latter directions
are trace-orthogonal to the indicated units. Hence skew-adjointness
of $K_x$ persists, as do $K_xI=0$, $K_x^2=0$, and square-zero
matrix multiplication on its image.

For clarity, the relevant entries preserve two disjoint coordinate
spaces. The first uses $L_0$ in the first half and $R_0$ in the
second, and the second uses $R_0$ in the first half and $L_0$
in the second. On the first space we have the ordinary units of the
previous construction. On the second, after identifying paired
indices, each unit is replaced by its transpose, with an additional
factor $\delta$ on off-diagonal blocks. These statements concern
the test directions and their images under the shear. They need
not hold for arbitrary matrices in $V_J$.

In a nonzero trace cycle the number of off-diagonal steps is even.
The product of the signs on the second copy is therefore one.
Transposition reverses the order of the factors, and extraction of
the mixed coefficient sums over all orders. Consequently the two
copies contribute equally. The mixed cubic coefficient in
\eqref{qp:threeunits} is now $2\lambda x_{pa}$, and the negative
mixed fourth coefficient in \eqref{qp:fourunits} is
$2\lambda x_{pa}x_{qb}$. Trace and pairwise orthogonality remove
the extra terms from exponentiating the logarithm just as before.

\begin{proof}[Proof of Theorem~\ref{qp:mirrors}]
The third jet is affine-linear because any two factors from
the lower block are adjacent in a cyclic word of length three.
Divide both readings just obtained by $2\lambda$. The inverse
coordinates and products are then identical to those in the ordinary
case. The coordinate ring proof using Lemma~\ref{qp:chart} applies.
For the empty case use the four independent traceless replacement
directions, extend their four dual forms to vanish at $I$, and
multiply their product by $(\operatorname{tr}(X)/m)^{d-4}$ to
vary the mixed coefficient while holding the third jet fixed.
All replacements use integer directions and rational scalars. The
proofs of the corollaries depend only on existence of the indicated
scheme sections.
\end{proof}

\section{Degrees for the symmetric determinant and the Pfaffian}
\label{qp:degrees}

\begin{theorem}\label{qp:high}
For the two families just defined, uniformly for $3\le b\le d$
as $n$ tends to infinity,
\[
                 \deg\mathcal J_{J,b}=b^{\Theta(n^4)}.
\]
The second Taylor image has degree one. In particular the full
orbit closures have degree $n^{\Theta(n^4)}$. The same uniform
bounds for $b\ge3$ hold for the worst set-theoretic defining degree
among closed linear images of $\mathcal J_{J,b}$.
\end{theorem}

For order two the Hessian of $F_J$ at the identity is
\[
 (X,Y)\longmapsto
 \lambda^2\operatorname{tr}(X)\operatorname{tr}(Y)
       -\lambda\operatorname{tr}(XY).
\]
It is nondegenerate on the trace-zero subspace, and the scalar
line is orthogonal to that subspace and has value $d(d-1)$ on
the pair $(I,I)$. Given a nondegenerate symmetric form with
nonzero value on that pair, scale the displayed form to match
the value and choose an isometry on the orthogonal complements.
This gives a unital change of variables. Euler's identities
recover all lower terms from the Hessian. The second image is
therefore dense in the linear space allowed by those identities.
The upper bound for the other orders is \eqref{qp:upper}.

\subsection{Orders four and higher}

Take
\[
 r=\min\{\lfloor b/2\rfloor,\lfloor l/2\rfloor\},
 \qquad b\ge4,
\]
and suppose $l\ge4$. Within the section of
Theorem~\ref{qp:mirrors}, regard each $P$-unit $p$ as an ordinary
$l$ by $l$ matrix unit on the first of the two spaces used above.
Its shear image in the lower $R$ block is an arbitrary matrix
$M_p$ whose entries are a rearrangement of the row $(x_{pa})_a$.
Constrain each $M_p$ independently to a fixed linear subspace of
dimension $(l-r+1)^2$ in which every nonzero element has rank at
least $r$. Such a subspace exists since matrices of rank at most
$r-1$ have codimension $(l-r+1)^2$, and a general projective
linear space of dimension one less than this codimension misses
their projectivization. These restrictions are affine-linear in
third-order data. The resulting parameter space has dimension
\[
                    D=l^2(l-r+1)^2.
\]

Let $Z'$ be an arbitrary upper direction in the $R$ block.
For $p,Z'$ and their mirrored copies, evaluate the normalized
form after the shear on $I+up+vZ'$, using the notation $p,Z'$
also for the resulting paired directions. On the first space the
$P$ and $R$ rectangles contribute separate block determinants.
With $M=M_p$, their product is
\begin{equation}\label{qp:factor}
        (1+uv\operatorname{tr}(MZ'))\det(I_l-uvMZ').
\end{equation}
Indeed, if $L$ sends each $p$ to $M_p$, the first lower block
is $-vL^*(Z')$ by skew-adjointness for the rectangular trace
duality. Its pairing with $up$ gives $-uv\operatorname{tr}(MZ')$.
The product of the two blocks in this pair has rank at most one
because $p$ is a matrix unit. Taking the Schur complement of the
identity block therefore gives the scalar factor. On the $R$
rectangle the upper and lower entries are $vZ'$ and $uM$, giving
the determinant factor. The $Q,S$ copy of the parameter matrix
has zero input.

The mirrored determinant equals the same expression by transposition
and the two matching signs. For the symmetric determinant, the
total evaluation is thus \eqref{qp:factor} squared. For the
normalized Pfaffian the constant term is one and the square is
that same square, so the evaluation is \eqref{qp:factor} itself.
Write $a=2$ and $a=1$, respectively, for these two exponents.

The coefficient of $u^rv^r$ is accessible since $2r\le b$, and
is homogeneous of degree $r$ in the parameters. If the parameters
are nonzero, take $p$ with $M_p\ne0$. Choose an $r$-plane in the
image of $M_p$. On this plane prescribe an endomorphism with the
$r$ distinct $r$th roots of unity on the diagonal, extending it
by zero on a complement. A right inverse for $M_p$ on the plane
gives $Z'$ with $M_pZ'$ equal to this endomorphism. Its trace
is zero since $r\ge2$. The evaluation reduces to
$(1-(uv)^r)^a$, with coefficient $-a$ at $u^rv^r$.

These linear readings have no common nonzero zero on the parameter
space. By the degree test of Lemma~\ref{dp:test}, the degree is at least
$r^D$. Here $D=\Omega(n^4)$ and $\log r=\Omega(\log b)$ uniformly
in the stated range. This proves the lower bound through all orders
from four onwards.

\subsection{Rigidity from a complementary summand}

For order three the preceding shears would give only linear
coordinates. We need some products of their image matrices to be
nonzero. This changes the problem of proving that the restricted
jets give an affine-linear section. We solve it by recovering
multiplication from the directions involving a fixed auxiliary
summand.

On the chart of Lemma~\ref{qp:chart} write $L_A$ for multiplication
by $A$ in the product obtained from the jet, and $L_A^0$ for
multiplication by $A$ in $\circ_0$. The identities
\[
 [L_A^0,L_B^0]C=\tfrac14[[A,B],C],
 \qquad [[L_A,L_B],L_C]=L_{[L_A,L_B]C}
\]
follow from matrix multiplication in the first case and the
derivation property of an inner matrix commutator in the second.
Indeed the second identity is transported from the standard
product on orbit points and extends by regularity to the chart.
These are elementary identities of special Jordan algebras,
as in the framework of \cite{Jacobson}.

\begin{lemma}\label{qp:connector}
Split the underlying space of the bilinear form $J$ as an
orthogonal sum $E\oplus H_0$ of nondegenerate spaces, with
$H_0\ne0$. Let $\mathcal A\subset V_J$ be the space of
self-adjoint matrices with zero $E,E$ block. Suppose a point of
$\mathcal J_{J,3}$ agrees with the normalized base jet through
order two and satisfies $L_A=L_A^0$ for all $A\in\mathcal A$.
Then it equals the base jet. Moreover an automorphism of the
standard Jordan product fixing $\mathcal A$ pointwise fixes $V_J$
pointwise.
\end{lemma}

\begin{proof}
Let $e_0$ be the projection onto $H_0$. For arbitrary maps
$C,D:H_0\to E$ write
\[
 A_C=\begin{pmatrix}0&C\\C^*&0\end{pmatrix},
 \qquad A_D=\begin{pmatrix}0&D\\D^*&0\end{pmatrix},
\]
where adjoints use the two restricted forms. All three matrices
are in $\mathcal A$. The derivation identity determines
multiplication by $[L_{A_C},L_{e_0}]A_D$, and that multiplication
agrees with the standard one. Four times this vector is
\[
 [[A_C,e_0],A_D]=
 \begin{pmatrix}
      CD^*+DC^*&0\\0&-C^*D-D^*C
 \end{pmatrix}.
\]
The lower diagonal block is already in the prescribed space.
The upper blocks span all self-adjoint endomorphisms of $E$.
In fact choose $u,v\in H_0$ with $\langle u,v\rangle=1$ for
the form on $H_0$. Put $Cz=x\langle u,z\rangle$,
$Dz=y\langle v,z\rangle$ for arbitrary $x,y\in E$. Direct use
of the adjoint rule gives
\[
   (CD^*+DC^*)w
       =\delta x\langle y,w\rangle+y\langle x,w\rangle .
\]
These span the self-adjoint space by nondegeneracy, identifying
endomorphisms with tensors of the prescribed symmetry. Hence all
multiplications agree. The cubic log term is determined by those
multiplications and the fixed trace pairing. This proves the first
assertion. For the second, a product automorphism fixing the
displayed generators fixes each commutator expression applied to
$A_D$. The same span argument proves the result.
\end{proof}

\subsection{A cubic section for both symmetry types}

Take one hyperbolic pair of indices as $H_0$ in
Lemma~\ref{qp:connector}, with orthogonal complement $E$.
Use the diagonal-block matrices
\[
                   \iota(D)=\operatorname{diag}(D,D^{\mathsf T},0_e)
\]
where $D$ has zero row and column on the chosen auxiliary index.
Their space is nondegenerate for trace, with
$\operatorname{tr}(\iota(D)\iota(D'))=2\operatorname{tr}(DD')$.
Inside the remaining $n-1$ indices choose seven disjoint groups
of size $h=\lfloor(n-1)/7\rfloor$. Let $U_{ij}$ denote the
ordinary $h$ by $h$ block with row group $i$ and column group $j$
in $D$. Consider two arbitrary linear maps
\[
       L:U_{54}\to U_{12},\qquad M:U_{76}\to U_{23}.
\]
Adjoin the negative trace adjoints on $U_{21}$ and $U_{32}$,
respectively, extend by zero on other blocks, and transport by
$\iota$. Extend by zero on the trace-orthogonal complement of
the indicated copy of the matrix space. Call the resulting
operator $K$.

As before $T=1+K$ is a unital trace isometry with inverse $1-K$.
Indeed $K$ is skew-adjoint, $K^2=0$, and the identity pairs to
zero with the image. It fixes $\mathcal A$ pointwise in the
sense that $T|_{\mathcal A}=1$. All matrices in the image of
$K$ are supported on $E$, so
\[
                  \operatorname{tr}(A(KX)(KY))=0
       \quad(A\in\mathcal A,\ X,Y\in V_J).
\]
Consequently the second jet of $F_J\circ T$ is fixed, and the
third log derivative with one argument in $\mathcal A$ depends
affine-linearly on $L,M$. At fixed second jet these data are
affine-linear in ordinary third-order coordinates.

This affine dependence is injective. If the data agree with those
for $K=0$, Lemma~\ref{qp:connector} gives equality of the entire
third jet. As the log derivatives transport the standard product
by $T$, this makes $T$ an automorphism of that product. The second
part of the lemma gives $T=1$, proving triviality of the kernel of
the linear part.

Constrain the second jet to the base value and the indicated
third-order data to the affine image of the parameters. For any
point on this section recover $T$ by the preceding linear inverse
and compose the jet with $T^{-1}$. This composition preserves
membership in the closed jet image since the substitution fixes
$I$. The resulting jet agrees with the base jet in all prescribed
slots, since $T^{-1}$ fixes $\mathcal A$ and the other two slots
vary freely. By Lemma~\ref{qp:connector} it is the base jet. Thus
the original section consists precisely of the jets of the forms
$F_J\circ T$. Any further linear restrictions on $L,M$ are also
imposed by affine-linear equations on the jet.

For $p\in U_{54}$, $q\in U_{76}$ and $z\in U_{31}$ take the
mixed cubic coefficient on $\iota(p),\iota(q),\iota(z)$.
The contributing cycle in the original block uses $Lp,Mq,z$.
The transposed block contributes the reverse cycle with equal
trace. All three directions are traceless, so the result is
\[
                     2\lambda\operatorname{tr}((Lp)(Mq)z).
\]
These quadratic readings vanish simultaneously exactly when
every $Lp$ kills the span of all images of $Mq$. If that span
has dimension $a$, its choice costs $a(h-a)$ parameters, and
the two maps together have at most
$h^2(h(h-a)+ha)=h^4$ remaining parameters. Inside the
$2h^4$-dimensional space of pairs, the bad locus thus has
dimension at most $h^4+h^2/4$. A general linear subspace of
dimension $\lfloor h^4/2\rfloor$ avoids it away from zero.
The degree test gives the lower bound
$2^{\lfloor h^4/2\rfloor}$ at order three.

Together with \eqref{qp:upper} this completes the uniform
estimates in Theorem~\ref{qp:high}. At order $d$ Taylor
expansion is a linear embedding of the space of degree-$d$
forms. Finally the projection argument of Lemma~\ref{dp:proj}
applies to these irreducible cones and gives the assertion on
defining degrees of closed linear images.

\section{Two families of finite sections and their monodromy}\label{mon:sec}

We give a geometric comparison within the same fixed affine space of
third jets. The number of points in a finite section by itself records
neither the local algebra at a collision nor the permutations of the
points in a varying section. Here both can be varied explicitly while
keeping the entire family in the orbit.

\subsection{The fourth-order embedding of the parameter space}

Use any of the quadratic constructions above and write $N$ for its
parameter count. Restrict $j_4$ to $x\mapsto F_x$. In the affine
span of this restriction, a change of affine coordinates identifies
the map with
\[
   x\longmapsto \big(x_i,\ x_i x_j\ (1\le i\le j\le N)\big).
\]
Indeed the pullbacks of affine-linear forms span all polynomials of
degree at most two by Theorem~\ref{qp:quadratic} and its variants.
All pullbacks have degree at most two. Passing to the affine span
removes the kernel of this pullback on affine-linear forms. Thus the
projective closure in the projective completion of the affine span
is the quadratic Veronese of $\mathbb P^N$. Homogenizing by $z$
gives precisely the coordinates $z^2,zx_i,x_ix_j$. In particular
its degree is $2^N$, by pulling hyperplanes back to quadrics.

This calculation is for the embedded image in fourth-order data.
The same affine parameter space in the full coefficient space may
carry higher-degree coordinates. General hyperplanes there need not
induce quadrics. In the next calculation the equations are deliberately
chosen from the fourth-order data.

\subsection{Independent squares and successive squares}

One may keep fewer parameters by setting the unused inverse coordinates of the shear to zero. Take $N\ge2$, put $D=2^N$, and vary the right sides of the following
equations. All variables on the right other than the $x_i$ are base
coordinates for the family. Each equation is an affine-linear
condition on the polynomial coefficients for each fixed base point.
\begin{align}
 x_i^2&=b_i \quad(1\le i\le N), \label{mon:ind}\\
 x_i^2&=x_{i+1}\quad(1\le i<N),\qquad
 x_N^2=c x_1+b. \label{mon:seq}
\end{align}
The first line and the second line specify separate families.
In \eqref{mon:seq}, $c$ is a scalar parameter and $c x_1$ is
implemented by varying a coefficient of one of the linear conditions.
All identities of functions on the shear section remain identities
after scalar extension by the polynomial ring of the base. Thus
the following calculation describes the scheme families themselves.

\begin{proposition}\label{mon:flat}
Both families are finite flat of degree $D$. At the base origins
the two fibers are supported at $F$, with local rings respectively
\[
    \C[x_1,\ldots,x_N]/(x_1^2,\ldots,x_N^2),
                \qquad \C[t]/(t^D).
\]
On the complement of the branch locus the first family has monodromy
$(\mathbb Z/2)^N$ acting regularly. The second, even on the line
$c=1$, has the full symmetric group on $D$ letters.
\end{proposition}

\begin{proof}
Successive division by monic polynomials makes the first coordinate
ring free over $\C[b_1,\ldots,b_N]$ with the squarefree monomials as
basis. On the complement of $\prod_i b_i=0$ each point is specified
by one choice of root per coordinate. Analytic continuation around
$b_i=0$ flips just that sign, and any continuation can only change
these signs. The resulting group acts regularly on each fiber.

For the second family substitute $x_i=t^{2^{i-1}}$ in increasing order.
Elimination by the monic linear relations for the successive $x_i$
gives exactly
\[
                   \C[b,c,t]/(t^D-ct-b).
\]
This is free with basis $1,t,\ldots,t^{D-1}$. Specializing $(b,c)$
to $(0,0)$ gives the asserted ring. At $c=0$ and $b\ne0$ there are
$D$ distinct points. Their continuation around $b=0$ acts by one
$D$-cycle.

On $c=1$ the polynomial map $f(t)=t^D-t$ has $D-1$ distinct
critical points, the solutions of $D t^{D-1}=1$. Its value at such
a point is $-(D-1)t/D$, so the critical values are different.
The argument is the classical symmetric-monodromy calculation for
Morse polynomials, compare \cite[Theorem~4.4.1]{Serre}. We spell out
the topological argument over $\C$. The inverse image of the affine
line minus the finite critical values is the line minus a finite set
and is connected. Hence the covering is transitive. A small loop about
each critical value acts as one transposition, since the unique
critical point over it is simple and all other points are unramified.
Loops about those values generate the fundamental group of the
punctured affine line. The graph on the fiber with these transpositions
as edges is connected by transitivity. Along a path, conjugating edge
transpositions yields the transposition of the endpoints. They
therefore generate the full symmetric group.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[>=Stealth,every node/.style={font=\small}]
\foreach \x/\y/\lab in {0/0/{--},0/2/{-+},2/0/{+-},2/2/{++}}{
  \fill[ink] (\x,\y) circle(2.8pt);
  \node[above right] at (\x,\y) {$\lab$};}
\draw[sea,thick] (0,0)--(2,0) (0,2)--(2,2);
\draw[ink,dashed,thick] (0,0)--(0,2) (2,0)--(2,2);
\node at (1,-.62) {Independent signs};
\draw[thick,->,ink] (3.5,1)--(5,1);
\node[align=center] at (4.25,1.62) {Change of\\section};
\foreach \x/\lab in {6.3/1,7.7/2,9.1/3,10.5/4}{
 \fill[ink] (\x,1) circle(2.8pt);
 \node[above] at (\x,1.08) {$\lab$};}
\draw[sea,thick] (6.3,1)--(10.5,1);

\node at (8.4,-.62) {Individual transpositions};
\end{tikzpicture}
\caption{Two actions on four solutions for $N=2$. On the left the two
parallel edges of a given style act together. On the right a generating
set for the full group is drawn, without prescribing which loops give
these generators.}
\end{figure}

The local rings in Proposition~\ref{mon:flat} distinguish the two
collisions. For a finite local algebra with maximal ideal
$\mathfrak n$, use the polynomial
$\sum_i \dim(\mathfrak n^i/\mathfrak n^{i+1})z^i$.
In the first case it is $(1+z)^N$ and in the second it is
$1+z+\cdots+z^{D-1}$. Thus the former has embedding dimension $N$
and nilpotence index $N+1$, while the latter has embedding dimension
one and nilpotence index $2^N$. Both examples are intersections
through a smooth point of the original variety.

\subsection{An extremal contact length in the chart}

For a fixed $x^0$ assume a list of fourth-order linear conditions
on the shear section cuts out a finite reduced or nonreduced scheme
near $x^0$. Its local length is at most $2^N$. We give an argument
that allows arbitrarily many conditions and unrelated components
away from $x^0$.

Translate so the point is zero in $\mathbb A^N$, and let $I$ be
the ideal of the restricted quadrics in the regular local ring
$R=\C[x]_{(x)}$. Its radical is the maximal ideal. Choose $N$
constant linear combinations $g_i$ of the quadrics forming a system
of parameters. At each stage one can avoid all positive-dimensional
minimal components of the preceding local intersection, since the
given list cuts out a zero-dimensional germ and the field is
infinite. The combinations form a regular sequence as $R$ is
Cohen--Macaulay. There is a surjection
$R/(g_1,\ldots,g_N)\to R/I$.

To bound the length on the left one may use the isolated intersection
form of B\'ezout \cite[Chs.~7--8]{Fulton}.
Here is a direct reduction to the bound for distinct solutions.
Set $B=\C[[x_1,\ldots,x_N]]$ and let
$A=\C[[y_1,\ldots,y_N]]$ act by $y_i\mapsto g_i$. Choose
polynomials lifting a basis of $B/(g_1,\ldots,g_N)$, possible since
the quotient has finite length. They generate $B$ as an $A$-module:
expand modulo $(g)$, then express the remainder as $\sum g_i h_i$,
and repeat on the coefficients. The series converge since $(g)$ is
primary to the maximal ideal. They are also independent. Indeed the
Koszul resolution of the residue field of $A$ becomes exact in positive
degrees on tensoring with $B$ by regularity of the $g_i$. Thus
$\operatorname{Tor}_1^A(\C,B)=0$. Reducing the surjection from the
free module on the chosen generators modulo $(y)$ now gives zero
reduction of its kernel, so the kernel vanishes by Nakayama's lemma.
In particular $A$ injects into $B$.

Over $K=\operatorname{Frac}A$, the algebra $B\otimes_A K$ is a
finite field extension of degree equal to the length under study.
It is a quotient of $K[x]/(g_i(x)-y_i)_i$ since its module basis
consists of polynomials. This last algebra is finite over $K$:
the $g_i$ are algebraically independent by injectivity, so
$\C(x)$ is finite over $\C(g_1,\ldots,g_N)$, and the generic fiber
is the localization of $\C[x]$ over this smaller field, followed by
extension to $K$. The extension is separable. Hence over an algebraic
closure of $K$ the equations have at least the desired length in
distinct isolated solutions. Their degrees are at most two and
B\'ezout bounds the count by $2^N$. Completion preserves the original
length, proving the assertion. The two fibers above attain it.

This extremality is internal to the specified family of sections.
No upper bound of $2^N$ for arbitrary linear sections of the full
orbit closure is asserted.

\section{Finite observations near a prescribed cubic jet}\label{loc:finite}

The preceding construction realizes equations by cutting an orbit closure.
We now keep the output coordinates and forget the parameters. There are
two separate dangers. Points escaping to infinity can produce spurious
answers when we close the image. Even with all fibers under control,
the local multiplicity of an image can depend on how the parametrization
covers it. We handle the first question here and the second in
Section~\ref{loc:mult}.

\subsection{Observed coordinates}

Write $X$ for one of the three reduced orbit closures in
Theorems~\ref{qp:quadratic} and~\ref{qp:mirrors}, in the normalized
coordinates of those constructions. Let $F$ be its distinguished orbit
point. Use $\gamma_i$ for the homogeneous Taylor term of order $i$ at the
base point, and $j_i$ for the list through order $i$. We will
use the following data established above.
\begin{enumerate}[label=(\roman*)]
\item There is a family $F_x$, $x\in\C^N$, of orbit points with
$F_0=F$, with constant $j_{2}$ and
\[
                 \gamma_3(F_x)=\gamma_3(F)+Lx
\]
for an injective linear map $L$.
\item The inverse image in $X$ of this affine space of third jets is
precisely the family, with its scheme structure. On the open chart
of nonzero value and nondegenerate logarithmic Hessian, all terms
are regular functions of $j_{3}$.
\item Every coordinate $x_i x_j$ on the family is the restriction of
a linear reading of $\gamma_4$. The functions $x_i$ are available by
linear readings through order three, using $\gamma_0$ to supply constants.
\end{enumerate}
Throughout we may also use any smaller positive $N$ by restricting the shear to its first $N$ coordinates and fixing the rest to zero.

A reading is a linear functional on a vector space of jets, hence a linear
functional on the original coefficient space. When constructing one, an
affine expression on the slice is implemented by multiplying its constant
term by $\gamma_0$, which is one on the slice.

Choose a linear left inverse $D$ to $L$ on the ambient cubic space.
For an arbitrary input $G$ define
\[
 \begin{split}
  c(G)&=\gamma_3(G)-\gamma_0(G)\gamma_3(F),\qquad \xi(G)=D c(G),\\
  u(G)&=\big(j_{2}(G),(1-LD)c(G)\big),\qquad u_0=u(F).
 \end{split}
\]
Thus $u$ is observed and $\xi$ is initially hidden. The pair $(u,\xi)$
recovers the full third jet by linear operations. On $X$, the equations
$u=u_0$ cut out precisely $F_x$, with $\xi=x$. In particular no
choice of a decomposition or change of basis is needed to define
$\xi$.

Given a polynomial map $q=(q_1,\ldots,q_s)$ on $\C^N$ of degree at
most two, fix linear readings $w$ through order four satisfying
$w(F_x)=q(x)$. Put
\begin{equation}\label{loc:obs}
 \pi(G)=(u(G),w(G)),\qquad
 Y=\overline{\pi(X)}\subset U\times\C^s,
\end{equation}
where $U$ is the vector space in which $u$ takes values. The closure has
its reduced structure. Using all coordinates of the ambient space
$U\times\C^s$ means that $w$ may be a redundant list. We do not
require the observations to be linearly independent on the original
coefficient space.

\begin{lemma}[Dependence on the hidden coordinates]\label{loc:poly}
On a principal affine neighborhood of $u_0$ in $U$, there are
polynomials $Q_i(u,\xi)$ of degree at most two in $\xi$, with
coefficients regular in $u$, whose restrictions to the source agree
with $w_i$. They satisfy $Q_i(u_0,\xi)=q_i(\xi)$ identically.
On that neighborhood the coordinate algebra of the source is generated
over the algebra of $u$ by $\xi_1,\ldots,\xi_N$.
\end{lemma}

\begin{proof}
Invert the value and the determinant of the logarithmic Hessian after
clearing powers of the value. Both depend only on $u$. The regular
reconstruction formula expresses the full polynomial using $u,\xi$
with precisely such denominators. For the sharper fourth-order
statement write $H$ for the negative logarithmic Hessian, $\tau$ for
the first logarithmic derivative and $\circ$ for the recovered product.
The first two are fixed by $u$. The product is affine-linear in $\xi$
because the only new derivative is the third. The trace pairing is
invariant in the sense $H(A\circ B,C)=H(A,B\circ C)$.
On the chart we have
\[
 \tau(Z^{\circ4})=H(Z\circ Z,Z\circ Z).
\]
This follows from the ordinary trace formula on the dense orbit and
regularity. It holds with the trace normalization of the Pfaffian as
well. In the expansion of the exponential of the logarithm, the other
contributions of total order four involve at most one cubic term.
This gives the claimed dependence. Evaluating on every $F_x$ proves
the identity at $u_0$.
\end{proof}

\subsection{A uniform affine neighborhood}

For $q_i$ as above let $q_i^{[2]}$ denote its homogeneous quadratic
part, allowed to be zero. The hypothesis below means that the
homogenized equations at infinity have empty common zero set as a
projective scheme over $\C$.
\begin{theorem}[Finite projection near the whole slice]\label{loc:finiteThm}
Suppose
\begin{equation}\label{loc:base}
  \{x\in\C^N:q_i^{[2]}(x)=0\text{ for every }i\}=\{0\}.
\end{equation}
There exists a principal open $U'$ containing $u_0$ such that
\[
   X' = X\cap u^{-1}(U') \longrightarrow
   Y' = Y\cap(U'\times\C^s)
\]
is finite and surjective. For every $b\in\C^s$ its fiber at $(u_0,b)$
is the scheme defined by $q_i(x)=b_i$.
 In particular
\[
   \{b:(u_0,b)\in Y\}=q(\C^N).
\]
Every point on this observed slice lifts to an actual orbit point.
\end{theorem}

\begin{proof}
Work first over the principal neighborhood in Lemma~\ref{loc:poly}.
Write $B$ for its coordinate algebra and $S_m$ for the space of forms
of degree $m$ in $\xi$ over $\C$. Condition~\eqref{loc:base} and the
Nullstellensatz imply that the homogeneous ideal of the $q_i^{[2]}$
contains every form of some degree $m\ge2$. Indeed it contains a
positive power of each variable, so all monomials of sufficiently
high degree belong to it. Consider the matrix over $B$ of the map
\[
 (B\otimes S_{m-2})^{s}\longrightarrow B\otimes S_m,\qquad
 (h_i)\longmapsto\sum_i h_i Q_i^{[2]}(u,\xi).
\]
At $u_0$ it has full row rank. Invert one full minor nonzero there,
denote the resulting ring by $B'$ and its spectrum by $U'$.
The map is now split surjective. In particular for each monomial
$\xi^\alpha$ of degree $m$ there is an identity
\[
 \xi^\alpha=\sum_i h_{\alpha i}(u,\xi)\,Q_i(u,\xi)
                            +R_\alpha(u,\xi),
 \qquad \deg_\xi R_\alpha<m ,
\]
where the $h_{\alpha i}$ are homogeneous of degree $m-2$.

In the coordinate ring of $X'$ replace $Q_i$ by $w_i$. Multiplication
by extra monomials and induction on degree express every $\xi$-monomial
in the module generated by those of degree less than $m$ over the
subalgebra generated by $B'$ and the $w_i$. By Lemma~\ref{loc:poly}
these monomials suffice for the whole coordinate algebra of $X'$.
The subalgebra is the coordinate ring of $Y'$, since localization in
the recorded coordinates commutes with taking the image subalgebra.

This proves finiteness, and lying over proves surjectivity. Equivalently
the finite map has closed image in the indicated open, which it meets
densely. The fiber computation follows by first imposing $u=u_0$
scheme-theoretically and then imposing the $w_i$. The resulting ring is
$\C[x]/(q_i-b_i)_i$. The orbit assertion follows from the construction
of $F_x$.
\end{proof}

\begin{remark}[Two base changes]\label{loc:basechange}
The fiber computed in this theorem is in the source. The assertion on
the intersection in the target is set-theoretic. A subalgebra inclusion
can cease to be injective after passage to a quotient of the base.
For example $\C[t^2,t^3]\subset\C[t]$ becomes noninjective modulo
$t^2$ since $t^3$ survives only on the left. We will compute a local
invariant of $Y$ directly, without assuming that the indicated
intersection has the scheme structure of the polynomial image.
\end{remark}

There is also a useful quantitative version of the exclusion of
unbounded lifts. On the unit sphere in $\C^N$ the norm of the vector
of leading forms at $u_0$ has positive minimum, say $\eta$.
Continuity gives a Euclidean neighborhood on which
\[
    \|Q(u,\xi)\|\ \ge\ \tfrac12\eta\|\xi\|^2-C(1+\|\xi\|)
\]
for a fixed $C$. Thus convergence of the outputs bounds all hidden
coordinates, and reconstruction bounds all the remaining jets. This
argument alone proves the pointwise converse, since over $\C$ a
constructible set is Euclidean dense in its Zariski closure. The
module argument supplies the extra local structure needed below.

\subsection{A hypersurface of degree exponential in the number of parameters}

For $N\ge1$ take
\[
               q(x)=(x_1^2,\ldots,x_N^2,\ \textstyle\sum_i x_i).
\]
Write its outputs as $a_1,\ldots,a_N,b$. With independent formal
square roots, set
\begin{equation}\label{loc:norm}
  R_N(a,b)=\prod_{\epsilon\in\{-1,1\}^N}
      \left(b-\sum_{i=1}^N\epsilon_i\sqrt{a_i}\right).
\end{equation}
This is the norm of a linear form under the independent sign actions.
Signed radical products of this kind also arise for sums of distances
in the algebraic study of the $k$-ellipse \cite{NPS}.

\begin{proposition}\label{loc:hyp}
The reduced intersection of the observed variety with $u=u_0$
is the irreducible hypersurface $R_N=0$ of degree $2^N$.
Every polynomial vanishing on the observed variety and separating
any exterior point of this slice has degree at least $2^N$.
\end{proposition}
\begin{proof}
Substitute $a_i=t_i^2$. The product belongs to $\C[t_1^2,\ldots,t_N^2,b]$
by invariance under each sign change, including when some entries will
later be specialized to zero. Its monic linear factors over $\C[t,b]$
are distinct. They form one orbit under the sign group. A factorization
in the smaller ring would give an invariant subset of this orbit.
The only possibilities are the empty set and the whole set, and units
remain constants. This proves irreducibility. The degree in $b$ is
$2^N$ and the total degree cannot exceed this since replacing $t_i^2$
by $a_i$ only lowers degree. Theorem~\ref{loc:finiteThm} identifies
the zero set. Restricting a separator to the affine space of the
slice gives a nonzero polynomial divisible by $R_N$.
\end{proof}

\begin{example}\label{loc:two}
With two hidden entries the polynomial is
\[
 R_2=(b^2-a_1-a_2)^2-4a_1a_2 .
\]
At $(a_1,a_2,b)=(1,1,0)$ the two choices $(1,-1)$ and $(-1,1)$
both work. The lowest nonzero term in increments $(s,t,v)$ is
$(s-t)^2-4v^2$.
 At the origin all signs give the same
preimage. The quadratic initial form there is $(a_1-a_2)^2$.
Thus two different mechanisms produce multiplicity two, a collision of
different points and ramification at a single point. We will see both
phenomena in the ambient observed variety.
\end{example}

\begin{corollary}[An explicit fourth-order lower bound]\label{loc:sharp}
For each matrix family of Theorems~\ref{qp:quadratic}
and~\ref{qp:mirrors}, the largest set-theoretic defining degree among
closed linear images of the fourth jet is $2^{\Theta(k^4)}$, where
$k$ denotes matrix size. The lower bound holds with rational readings
and an explicit rational exterior point of polynomial bit length.
\end{corollary}
\begin{proof}
The upper estimate follows from normalized parametrization through
degree four and the projection bound proved above. The number of
parameters is $O(k^4)$ and the parametrization has degree at most five.
For the lower estimate use Proposition~\ref{loc:hyp} with
$N=\Theta(k^4)$. Take $a_i=4^{i-1}$ and $b=0$. No signed sum of these
positive square roots is zero, since the largest exceeds the sum of
its predecessors. At least one defining equation must exclude that
point. The powers have bit length $O(N)$. The construction uses only
fixed-order polarizations and linear operations over the rationals.
A more detailed size analysis is given in Section~\ref{cnt:encoding}.
\end{proof}

\section{Local multiplicity of the full observed variety}\label{loc:mult}

We next allow several linear observations in addition to the squares.
This makes it possible to impose simultaneous constraints on the hidden
signs. We compute the Hilbert--Samuel multiplicity at a point of the
\emph{full} image closure, including the effect of all observed
coordinates transverse to the prescribed slice.

\subsection{The finite map has generic degree one}

Let $A$ be a complex matrix with $N$ columns and no zero column.
There is no independence requirement on its rows. Apply
Theorem~\ref{loc:finiteThm} to
\begin{equation}\label{loc:squares}
 x\longmapsto (x_1^2,\ldots,x_N^2,Ax).
\end{equation}
Write $Y_A$ for the observed closure and $\pi_A$ for the observation
map, with the fixed coordinates $u$ still included. Changing $Ax$
by a constant on the slice via a multiple of $\gamma_0$ amounts to an
invertible linear change on the target preserving $u$. Such constants
will be used freely.

\begin{lemma}\label{loc:bir}
The finite map onto the open subset of $Y_A$ in
Theorem~\ref{loc:finiteThm} is birational. Above some open neighborhood
of the entire prescribed slice of $Y_A$ it is the normalization map
and its source is smooth.
\end{lemma}
\begin{proof}
Choose $x$ outside all coordinate hyperplanes and outside the finitely
many proper linear spaces
\[
    A(\operatorname{diag}(\epsilon)-1)x=0,\qquad
             \epsilon\in\{\pm1\}^N,\quad\epsilon\ne\mathbf 1 .
\]
They are proper because no column of $A$ is zero. The fiber at the
corresponding point is a single reduced point. Indeed each square has
two simple roots, and the extra linear equations retain just one tuple.
This is a statement about the scheme fiber by Theorem~\ref{loc:finiteThm}.

Localize the finite extension of coordinate rings at this target point,
writing it as $R\subset S$. The class of $1$ generates $S/\mathfrak m_R S$
over the residue field. By Nakayama's lemma $S=R$. Since both rings
are domains this gives equality of function fields. Finally the
complement of the orbit in the source is closed, and its image in the
finite chart is closed. This image misses the entire slice under
consideration. Removing it puts the source inside the smooth orbit.
A finite birational map with normal source is the normalization, as
follows by taking the integral closure inside the common function
field.
\end{proof}

\subsection{A local calculation including zero coordinates}

For a closed point $y$ of an affine variety $Y$ let
$\operatorname{mult}_yY$ denote the Hilbert--Samuel multiplicity of its
local ring with respect to its maximal ideal. At a point outside
$Y$ put this number equal to zero. We use the convention that zero
square roots give only one choice of scalar.

\begin{theorem}[Multiplicity formula]\label{loc:formula}
For prescribed $a\in\C^N$ and $b$ in the target of $A$, put
\[
 \begin{split}
  y&=(u_0,a,b),\qquad Z(a)=\{i:a_i=0\},\\
  \mathcal L(a,b)&=\{x\in\C^N:x_i^2=a_i,\ Ax=b\}.
 \end{split}
\]
Let $A_Z$ denote the columns indexed by $Z(a)$, with rank zero for
the empty list. Then
\begin{equation}\label{loc:answer}
  \boxed{\displaystyle
  \operatorname{mult}_yY_A
   =2^{|Z(a)|-\operatorname{rank} A_Z}\,|\mathcal L(a,b)|.}
\end{equation}
In particular at points of $Y_A$ with nonzero square data in every
coordinate, smoothness is equivalent to uniqueness of the lift.
\end{theorem}

\begin{proof}
By Theorem~\ref{loc:finiteThm} the convention outside the variety
gives the stated formula if $\mathcal L(a,b)$ is empty. Otherwise write
$R=\mathcal O_{Y_A,y}$, $\mathfrak m=\mathfrak m_y$ and $D_0=\dim R$.
Let $S$ be the finite algebra above $R$ of Lemma~\ref{loc:bir}. Its
maximal ideals correspond exactly to $x\in\mathcal L(a,b)$ and its
localizations $S_x$ are smooth local rings of dimension $D_0$.
We recall why the appropriate sum is
\begin{equation}\label{loc:sum}
 e_{\mathfrak m}(R)=
       \sum_{x\in\mathcal L(a,b)} e_{\mathfrak m S_x}(S_x).
\end{equation}
By birationality the finite $R$-module $S/R$ is killed by a nonzero
element of the domain $R$, so has dimension less than $D_0$.
Additivity of the top term of the Hilbert--Samuel polynomial gives
$e_{\mathfrak m}(R)=e_{\mathfrak m}(S)$, viewing $S$ as an
$R$-module \cite[Ch.~11]{AM}. For each $t$ the Artinian ring
$S/\mathfrak m^t S$ splits into its local factors. The lengths are
complex dimensions, as all residue fields are $\C$. Comparing leading
terms proves \eqref{loc:sum}. In particular one must use the extended
target ideal in each summand.

Fix a lift $x$. The equations $u=u_0$ cut out a smooth affine
$N$-space scheme-theoretically. In the completed source ring at the lift
there are coordinates
\[
        v_1,\ldots,v_{D_0-N},\quad z_1,\ldots,z_N,\qquad
        z_i=\xi_i-x_i,
\]
such that the ideal generated by $u-u_0$ is $(v)$. Indeed take
$D_0-N$ linear combinations of these equations independent on the
conormal space and extend by the indicated coordinates on the shear
family. Together they give a regular system of parameters. Modulo the
chosen $v$ the ring is a power series ring in $z$, and its quotient
by all pin equations is the same power series ring with these same
coordinates. This proves the ideal assertion. Completion preserves the
finite lengths defining the multiplicity.

Modulo $(v)$ the remaining generators of $\mathfrak m$ pull back to
$2x_i z_i+z_i^2$ and the entries of $Az$. For $i\notin Z(a)$ the
factor $2x_i+z_i$ is a unit. The resulting ideal in the full completed
ring is therefore
\[
    (v,\ z_i\ (i\notin Z(a)),\ A_Z z_Z,\ z_i^2\ (i\in Z(a))).
\]
Choose a basis for the linear forms in this list and complete it to
linear coordinates. There are $h=|Z(a)|-\operatorname{rank}A_Z$
remaining variables $t_1,\ldots,t_h$, which can be chosen from the
original coordinates $z_i$ with $i\in Z(a)$.
Denote the chosen linear forms by $l$ and the extended ideal by $I$.
We have
\[
  J=(l,t_1^2,\ldots,t_h^2)\subset I\subset(l,(t_1,\ldots,t_h)^2).
\]
For $m>h$, $J^m\subset I^m\subset J^{m-h}$. Indeed in a product
of $m$ generators of the rightmost ideal in the display, every $l$
counts as one and the quadratic factors supply at least their number
minus $h$ squares, by pairing equal variables. The power series
ring is free of rank $2^h$ over the power series ring in $l,t_1^2,\ldots,t_h^2$,
with basis the squarefree $t$-monomials. Hence the colength of $J^m$ is
\[
                   2^h\binom{m+D_0-1}{D_0}.
\]
The two comparisons give $e_I=2^h$. Summing proves
\eqref{loc:answer}.

At a unique lift with no zero coordinate the fiber is reduced, so the
same Nakayama argument as in Lemma~\ref{loc:bir} identifies the target
local ring with the regular source local ring. Multiple lifts give
multiplicity greater than one, impossible at a smooth point.
\end{proof}

\begin{corollary}[Branches and tangent spaces]\label{loc:branches}
If all $a_i$ are nonzero, the analytic germ of $Y_A$ at a point
$(u_0,a,b)$ on it is a union of $|\mathcal L(a,b)|$ smooth branches
with pairwise distinct tangent spaces.
\end{corollary}
\begin{proof}
At each lift the kernel of the derivative of the observed map is
contained in the tangent space of the pin fiber. On that space the
derivative of the square list is invertible. Thus each smooth source
germ maps by an immersion, and the analytic constant rank theorem gives
a smooth embedded image germ. These exhaust the image near the point
by finiteness, or directly by the boundedness estimate following
Theorem~\ref{loc:finiteThm}. On intersecting each tangent space with
$\delta u=0$ we read the graph
\[
      \delta b=A\,\operatorname{diag}((2x_i)^{-1})\,\delta a .
\]
Different lifts give different matrices because no column is zero.
The image germs are consequently distinct of the same dimension and
none can contain another.
\end{proof}

The distinction between length and multiplicity is substantive even with
the pins fixed. For example, take $N=3$, $A=(1,1,1)$ and $a=b=0$,
where $a$ denotes the zero vector. The unique lift has fiber ring
\[
 \C[x,y]/(x^2,y^2,(x+y)^2)
\]
of length three. The multiplicity of the ambient observed variety is
four by Theorem~\ref{loc:formula}. In this example counting the length
of the fiber instead of using the extended ideal in the normalization
would give an incorrect answer.

\section{Which lifts lie over singular points?}\label{mat:sec}

The multiplicity calculation gives a direct geometric description of
the exceptional set on the parameter space. We state it for the same
matrix $A$ as in \eqref{loc:squares}. Retaining the matrix, rather than
just its rank, will be essential. Let $[N]=\{1,\ldots,N\}$. A set of
indices is called dependent if the corresponding columns of $A$ are
linearly dependent. A circuit of this column matroid is an
inclusion-minimal dependent set, in the sense of \cite{Oxley}. It is
unrelated to the arithmetic circuits of Section~\ref{qp:sections}.
For $S\subseteq[N]$ let
\[
    L_S=\{x\in\C^N:\textstyle\sum_{i\in S}A_i x_i=0\},
\]
where $A_i$ is column $i$. Define $\nu_A:\C^N\to Y_A$ by
$\nu_A(x)=\pi_A(F_x)$. Its image is the prescribed slice as a set.

\begin{theorem}[Linear arrangement over the singular locus]\label{mat:arr}
With the reduced structure on both sides,
\[
   \nu_A^{-1}(\operatorname{Sing}Y_A)
           =\bigcup_{\substack{S\subseteq[N]\\ S\ {\rm dependent}}} L_S .
\]
If the columns are independent the preimage is empty. Otherwise let
$g$ be the least cardinality of a dependent set. Both this preimage in
$\C^N$ and its image in the reduced slice have codimension $g-1$ in
their respective spaces. In particular their codimension need not be
determined by the number of rows and the rank of $A$.
\end{theorem}

\begin{proof}
Two points of the source with the same nonzero and zero squares differ
by sign changes on a subset $S$. Their linear observations agree
precisely when $x\in L_S$. If the points are distinct, then at least
one of the affected coordinates is nonzero, giving a dependence.
By Theorem~\ref{loc:formula} the presence of these two lifts implies
singularity.

If instead all affected coordinates of a dependent set are zero,
the kernel of $A_Z$ has positive dimension. Again the multiplicity is
greater than one. Thus every point on the right maps to a singularity.
Conversely, outside the union there is a unique lift and $A_Z$ has
independent columns. The nonzero coordinates are fixed locally by
their squares, and the zero coordinates are then fixed by the remaining
linear constraints, all scheme-theoretically. The resulting fiber has
length one. Nakayama's lemma applied to the finite map as in
Lemma~\ref{loc:bir} proves smoothness. This last argument uses only
the singleton fiber of length one, avoiding any general criterion
for regularity from multiplicity.

Each $L_S$ has codimension $\operatorname{rank}A_S$. A dependent
$S$ contains a circuit $C$ whose rank is $|C|-1\ge g-1$, and a
smallest circuit attains equality. The map $\nu_A$ is finite onto its
image because the square coordinates already give integral equations
for every source coordinate. Hence the image of the union has the
same dimension as the union, and the slice has dimension $N$.
\end{proof}

The indices in the union cannot in general be restricted to circuits.
For example let $A=(1,1,1)$ and $x=(1,1,-2)$. The full sum vanishes,
whereas none of the three pair sums vanishes. The lift $-x$ gives the
same observations. Looking only at minimal dependent sets would miss
this point. Circuits still suffice to compute the codimension.

\begin{corollary}[Recovering all column ranks]\label{mat:ranks}
For $S\subseteq[N]$ let $V_S$ be the coordinate subspace $x_i=0$
for $i\in S$. At a general point $x$ of $V_S$ one has
\[
 \operatorname{mult}_{\nu_A(x)}Y_A
                   =2^{|S|-\operatorname{rank} A_S}.
\]
Thus these multiplicities recover the entire rank function of the
column matroid.
\end{corollary}
\begin{proof}
Take every coordinate outside $S$ nonzero and avoid each relation
$\sum_{i\in B} A_i x_i=0$ for nonempty $B\subseteq[N]\setminus S$.
Each excluded condition is proper since every column is nonzero.
This leaves a unique lift and exactly the zero set $S$. The formula
now follows from Theorem~\ref{loc:formula}, including at the origin
when $S=[N]$.
\end{proof}

\begin{example}[One measurement and the number of components]
For $A=(1,\ldots,1)$ the exceptional set upstairs is the union of
the $2^N-N-1$ different hyperplanes
\[
              \sum_{i\in S}x_i=0,\qquad |S|\ge2 .
\]
A general point of any one of them has all coordinates nonzero
and belongs to no other hyperplane on this list. It has exactly two
lifts over its image, differing in the signs on $S$. Both lifts
belong to the same hyperplane. Hence the images of these hyperplanes
are pairwise distinct. Indeed equality of two images would put a
general point of the first over an image point with a lift on the
second. That lift would be one of the two just described, contradicting
generality. More explicitly, the sign change on $S$ preserves the
first hyperplane and maps the intersection of it with any other
hyperplane to a proper subspace of the first. One may avoid all
these proper subspaces simultaneously. The singular locus of $Y_A$
intersected with the slice therefore has exactly $2^N-N-1$
irreducible components as a reduced set. For $N=1$ the list is
empty and the map retains the original coordinate.
\end{example}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=0.91,>=Stealth, every node/.style={font=\small}]
\begin{scope}
\clip (-2.5,-2.3) rectangle (2.5,2.3);
\draw[gray!55,->] (-2.35,0)--(2.35,0);
\draw[gray!55,->] (0,-2.2)--(0,2.2);
\draw[ink,very thick] (-1,-3)--(-1,3) (-3,-1)--(3,-1) (-3,3)--(3,-3);
\draw[sea,very thick,dashed] (-3,2)--(2,-3);
\fill[black] (0,0) circle (2.5pt) node[above right] {$P$};
\fill[black] (0,1.4) circle (2.5pt) node[right] {$Q$};
\fill[black] (.55,-1.55) circle (2.5pt) node[right] {$R$};
\end{scope}
\node at (0,-2.72) {$x_3=1$};
\node[align=left,text width=6.4cm,anchor=west] at (3.2,0) {
Solid lines correspond to the three pairs. The dashed line comes
from the triple.\\[5pt]
$P=(0,0)$ has one ramified lift.\\[4pt]
$Q=(0,7/5)$ maps to a smooth point.\\[4pt]
$R=(11/20,-31/20)$ lies over a point with two lifts.};
\end{tikzpicture}
\caption{Preimage of the singular locus for the sum of three roots,
shown on an affine plane in parameter space. The other lift of the
image of $R$ has third coordinate $-1$, outside the plane.}
\label{mat:fig}
\end{figure}

\subsection{What changes when a column vanishes?}

The assumption on columns is necessary for the birationality
argument. For the reduced slice alone, a zero column lets the
corresponding sign vary without changing any of the specified
outputs. One can see the effect on local geometry without computing
a normalization. Take one hidden coordinate and observe only its
square, with no linear measurement. The slice is an affine line and
the generic fiber consists of two points. Its generic multiplicity is
one. This illustrates why counting preimages has to be justified
by the degree of the map. Away from the prescribed slice the
observation map can have additional transverse dependence. No generic
degree assertion for that larger map with zero columns is needed here.

\section{A single family for recognition, counting and equation lower bounds}
\label{cnt:start}

The purpose of this section is to keep the observations fixed while
varying only a list of bits. A product of independent sign choices
supplies the large degree. A different group of signs carries a
verification computation. A single extra bit determines which group
controls feasibility. This arrangement gives a degree obstruction at
\emph{every} negative input, while retaining all the positive witnesses
with their exact count.

\subsection{Complexity conventions and the assertion}\label{cnt:encoding}

We use ordinary bit complexity on the inputs to a uniform family.
A function in $\#\mathrm P$ counts accepting witnesses of polynomial
length for a deterministic polynomial-time test. In a parsimonious
reduction the output count equals the input count. We use the classical
Boolean satisfiability and counting framework of
\cite{Cook,Valiant}. We include the encoding details because additive
shifts in a count, or extra choices of auxiliary variables, affect the
geometric statement.

At each size we give the matrix order, the linear observation map
and a list of coordinates allowed to vary. The map is independent of
the bit values. We give the map on jets of order at most four by
rational matrices. Thus a coordinate of the input to the decision
problem is an \emph{observed value}. There is no hidden input form
supplied with these values. Membership asks if they lie in the
Zariski closure of the observations of orbit points. The ambient field
for this membership question is $\C$, also when all the prescribed
values are rational integers.

\begin{theorem}[Simultaneous family]\label{cnt:main}
For each of the three matrix families there are polynomial-time
constructible lists of linear observations through order four and
affine Boolean input families $y_\beta$ in the observation spaces.
Let $Y$ denote the closed observed variety at the corresponding size
and let $k$ denote matrix size. The following assertions hold for the
same construction.
\begin{enumerate}[label=(\alph*)]
 \item Deciding $y_\beta\in Y$ is NP-complete. Every positive input
 has a lift in the actual orbit.
 \item Computing $\operatorname{mult}_{y_\beta}Y$ with value zero
 off $Y$ is $\#\mathrm P$-complete under parsimonious reductions.
 The same count gives the number of analytic branches at each positive
 input.
 \item On every negative input, every polynomial vanishing on $Y$
 and nonzero at that input has degree at least $2^{\Omega(k^4)}$.
 \item On a subfamily with a guaranteed lift, singularity is NP-complete
 and smoothness is coNP-complete. Computing multiplicity on this
 subfamily is $\#\mathrm P$-hard by a reduction using one subtraction.
\end{enumerate}
Only zero and one need vary among the input coordinates. By fixed
changes of output coordinates the remaining prescribed values may
also be taken in $\{0,1\}$.
\end{theorem}

We separate the construction into three steps. The first concerns
Boolean computations, the second uses only squares and linear forms,
and the third takes place in the orbit closure.

\subsection{A uniform list of Boolean constraints}

Use $m\ge 1$ Boolean variables $p_1,\ldots,p_m$. List the
$(2m)^3$ ordered triples of signed literals, allowing repetitions.
One input bit $\beta_c$ per triple specifies the conjunction
\[
      \Phi_\beta(p)=
       \bigwedge_{c=(l_1,l_2,l_3)}
       (\neg\beta_c\lor l_1\lor l_2\lor l_3).
\]
A fixed circuit at each $m$ evaluates this expression. A shorter
clause can be padded by repeated literals and repeated copies of
one clause can be discarded. Variables with no selected occurrence
still count as freely assigned variables. Thus the number of
assignments is the usual count for a formula with a declared variable
list.

For completeness, a fixed polynomial-time Boolean verification
procedure on an input and a polynomial number of witness bits can
be unrolled into a polynomial-size Boolean circuit in polynomial
time. One may use one layer for each clock step, recording the state,
head and tape cells in the possible visited interval. The transition
function for each cell has constant description with a state marker
on the scanned cell. The input is hardwired, the witness bits are
free and the accepting output is required to be one. For each gate
use one variable and clauses imposing its complete truth table.
For instance $z=x\wedge y$ is imposed by
\[
       (\neg z\lor x),\quad(\neg z\lor y),\quad
                     (z\lor\neg x\lor\neg y).
\]
Negations and constants are imposed by binary or unary clauses.
This preserves the number of witnesses because each gate output is
forced. Listing all signed triples on the resulting variables costs
only a polynomial. This proves the completeness facts needed for the
family $\Phi_\beta$ without appealing to a many-one reduction whose
effect on counts might be unknown.

Introduce Boolean variables $e_c$ with the observed constraints
$e_c=\beta_c$. Introduce a Boolean selector $g$ and use a circuit
for the predicate
\begin{equation}\label{cnt:selector}
 (g\land\Phi_e(p))\ \lor\
 \left((\neg g)\land\bigwedge_i\neg p_i\right).
\end{equation}
Use all gate clauses and the true-output requirement as above.
For $g=1$ we have precisely the assignments desired. For $g=0$
there is one assignment of all remaining bits, for every $\beta$.
The wiring of \eqref{cnt:selector} and all its gate clauses depend
only on $m$.

\begin{lemma}[Unique linear slack]\label{cnt:slack}
The assignments of \eqref{cnt:selector} with the specified $e_c$ are
in bijection with the solutions in Boolean variables of a fixed linear
system whose right side is affine in $\beta$. Every variable can be
required to occur with a nonzero coefficient in this system.
\end{lemma}
\begin{proof}
Pad every gate clause, including the output clause, to three
literals by repetition. Evaluate a positive literal as $x$ and a
negative literal as $1-x$. If $s$ is their sum, use two private
Boolean variables $v,w$ and the single equation
\[
                            s+v+2w=4 .
\]
For $s=0$ this is impossible, and for each of $1,2,3$ the representation
of $4-s$ is unique. The input equations $e_c=\beta_c$ are already
linear. If a variable would have zero column because of cancellation,
one may add a new copy and the linear equality between the two. The
new variable is uniquely determined.
\end{proof}

\subsection{Adding the degree obstruction}

Let $s$ be the number of variables including all gate and slack
variables after Lemma~\ref{cnt:slack}. Replace each Boolean variable by
$(1+x_i)/2$ and record $x_i^2=1$. These equations have precisely the
intended meaning over $\C$. The resulting linear part has no zero
column. Introduce $M\ge s$ further coordinates $z_j$, record their
squares as $a_j$, and add the single output
\begin{equation}\label{cnt:sum}
                    \sum_{j=1}^M z_j+g=b.
\end{equation}
The affine constant in $g=(1+x_g)/2$ is implemented by the value coordinate.
The resulting observations on the shear family have the form of
\eqref{loc:squares}, up to an affine translation on the slice, and
every column of the linear part remains nonzero.

The actual query takes
\[
                a_1=\cdots=a_M=1,\qquad b=M+1.
\]
The sum in \eqref{cnt:sum} can now equal the target only when
$g=1$ and all $z_j=1$. This uses only the fact that the square roots
of one are the real numbers $1$ and $-1$. Consequently the
fiber is in bijection with satisfying assignments of $\Phi_\beta$.
Theorem~\ref{loc:finiteThm} gives equivalence with membership,
including arbitrarily degenerate limiting observations.
Theorem~\ref{loc:formula} and Corollary~\ref{loc:branches} give
the exact count in the full image since no square is zero.

Fix now a negative input $\beta$ and let $a,b$ vary temporarily,
keeping all other pins fixed. No assignment with $g=1$ exists,
independently of the values of $a,b$. The unique assignment with
$g=0$ makes the last test exactly $\sum z_j=b$. The resulting
intersection in the $(a,b)$ space is the hypersurface
$R_M(a,b)=0$ of Proposition~\ref{loc:hyp}. This entire hypersurface
is needed for the argument although the original query uses a single
point of its complement.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[>=Stealth, every node/.style={font=\small},
box/.style={draw=ink,rounded corners=2pt,align=center,inner sep=6pt},
flow/.style={->,thick,draw=sea}]
\node[box] (root) at (0,0) {Fixed input bits $\beta$\\All computation squares equal one};
\node[box] (left) at (-3.5,-2.1) {One extension\\with $p=0$};
\node[box] (right) at (3.5,-2.1) {One extension per\\satisfying assignment};
\node[box] (a) at (-3.5,-4.1) {$\sum z_j=b$\\Norm hypersurface};
\node[box] (b) at (3.5,-4.1) {$\sum z_j=b-1$\\Translated hypersurface};
\draw[flow] (root) -- node[above left]{$g=0$} (left);
\draw[flow] (root) -- node[above right]{$g=1$} (right);
\draw[flow] (left) -- (a);
\draw[flow] (right) -- (b);
\node[align=center,text=ink] (a1) at (-3.5,-5.5) {No lift at the query};
\node[align=center,text=ink] (b1) at (3.5,-5.5) {Unique auxiliary signs};
\draw[flow] (a) -- (a1);
\draw[flow] (b) -- (b1);
\end{tikzpicture}
\caption{The query uses $a_j=1$ and $b=M+1$. When the right branch
is absent, varying the last $M+1$ observations on the left still
forces every separator to contain a factor of degree $2^M$ on that
affine space.}\label{cnt:fig}
\end{figure}

A polynomial separating the query from $Y$ restricts to a nonzero
polynomial in these $M+1$ variables. Since it vanishes on this
hypersurface, its restriction is divisible by $R_M$. Thus every
separator has degree at least $2^M$. No assumption about the choice of
equations of $Y$ enters the argument.

\subsection{Uniformity and the promised positive instances}

\begin{proof}[Completion of the proof of Theorem~\ref{cnt:main}]
Choose $l=\lceil (2s)^{1/4}\rceil$ and use $N=l^4$ shear coordinates.
Take $M=N-s$. The ordinary determinant can use order $8l$.
For the two self-adjoint constructions take the even matrix size
$16l$ in the coordinates of Theorem~\ref{qp:mirrors}. Thus
$M\ge N/2=\Omega(k^4)$. All these sizes are polynomial in the number
of input bits and independent of their values. Larger sizes can also
be used by assigning every spare coordinate to the $z$ list.

In a matrix space of dimension $v=O(k^2)$, a Taylor list through
order four has at most $\binom{v+4}{4}=O(k^8)$ entries. The required
input to the observation map can be specified in that coordinate
system. One does not have to expand a degree-$k$ determinant as a
dense coefficient vector. Here are details of deterministic
construction in the bit model.
\begin{enumerate}
\item Use matrix units, or the rational paired units of the
self-adjoint constructions, as directions. The coefficients through
any fixed order at the unit come from traces of products of at most
that order, by the exponential formula. For the Pfaffian use the
one-half trace normalization. Thus the prescribed jets of $F$ and
the cubic differences of the shears can be computed by polynomially
many rational operations on numbers of polynomial bit length. The
linear functions extracting products use the displayed four-direction
coefficients of the preceding sections.
\item A rational left inverse of $L$ is obtained from a full-rank
minor. Clearing denominators first and using the determinant bound on
minors gives polynomial bit length for the inverse. This also holds
for a basis of the quotient observations if redundant rows are
discarded. Redundancy can simply be retained.
\item The remaining linear equations are gate equations, fixed
sums and pins. Subtracting a prescribed constant times the recorded
value is an invertible row operation when the value row is kept.
Leave that row equal to one. All other fixed constants can be
translated to zero, keeping the input entries $e_c$ themselves.
\end{enumerate}
These operations show uniform polynomial cost, and translations
implemented this way preserve the multiplicity and separating-degree
conclusions. They also exhibit the reduction from a list of Boolean
bits to a point in the observation space. Membership in NP and
counting in $\#\mathrm P$ on this list of queries follow from the
ordinary Boolean verifier. The previous paragraphs prove the hardness
claims.

Finally given any Boolean verification circuit $C(p)$, introduce a
bit $d$ and a circuit accepting
\[
       (d=0\ \land\ p=0)\quad\lor\quad(d=1\ \land\ C(p)=1).
\]
Encode it by the unique-extension clauses above and use the resulting
list of selected triples as the input to the construction. There is
now always a lift, and its count is one plus the count for $C$.
The construction can be indexed by the original list of clauses by
using $C=\Phi_\beta$, so that the subfamily has a total Boolean input
description. By Theorem~\ref{loc:formula} the observed point is
singular exactly when $C$ has an accepting assignment. The corresponding
certificates and their complements give the stated completeness
results on this subfamily. Subtracting one recovers the original
count.
\end{proof}

\subsection{The role of an irreducible fixed target}

It is worth distinguishing two sources of counting complexity.
One can arrange high multiplicity by building a different reducible
variety for each formula. For example homogenize Boolean coordinates
by $x_i^2=t x_i$ and impose the homogeneous gate conditions obtained
by giving each Boolean constant the same scale $t$. On the chart
$t=1$ the solutions are the truth assignments with their forced
gate extensions. At $t=0$ all coordinates vanish. If at least one
assignment exists, the reduced affine cone is a union of distinct
lines through the origin, and its multiplicity there is the number
of lines by additivity. The defining equations of this cone depend
on the formula.

In Theorem~\ref{cnt:main}, $Y$ is an irreducible variety determined by
the size parameter. The multiplicity is taken in this variety, with all
the pinned coordinates allowed to move in the local ring.
One can also see why smoothness of the original orbit causes no
contradiction. All source points in the relevant fibers are smooth.
The projection identifies distinct points, and the finite normalization
calculation determines exactly how they contribute. Related
computational investigations include Hilbert polynomials of varying
projective input varieties \cite{BL} and the study of local
multiplicities via complex links \cite{HN}. The input in our
construction consists only of the varying point in a fixed family
of linear images.

\subsection{Arithmetic consequences and their scope}\label{cnt:model}

For clarity we give the circuit implications with explicit conventions.
Polynomial inputs here are the scalar coordinates of the observed
point. A separator is a polynomial in those coordinates. We allow
arbitrary complex scalars, including different constants at each size.
For basic arithmetic circuit terminology see \cite{SY}.

\begin{corollary}\label{cnt:cost}
At every negative query of Theorem~\ref{cnt:main}, any separator
satisfies all the following lower bounds, including under
coefficientwise limits at the indicated cost.
\begin{enumerate}[label=(\roman*)]
\item An arithmetic formula with affine-linear leaves requires at
least $2^M$ leaves.
\item An algebraic branching program with affine-linear edge labels
requires a path with at least $2^M$ edges.
\item A division-free arithmetic circuit with binary products and
arbitrary affine-linear operations requires multiplicative depth at
least $M$, and in particular at least $M$ products.
\end{enumerate}
\end{corollary}
\begin{proof}
A formula of the stated type has degree at most its number of leaves
by induction on its root operation. A branching program is a sum of
products indexed by paths, each having degree at most its path length.
An arithmetic circuit at multiplicative depth $h$ has degree at most
$2^h$, by induction on that depth even in the presence of arbitrary
reuse. Each degree upper bound defines a closed linear space of
polynomials. Passing to a limit does not invalidate it. Apply the
pointwise degree obstruction.
\end{proof}

The degree argument permits repeated squaring. For instance a circuit
with $M$ products computes $X^{2^M}$. Thus an exponential lower bound
on degree alone cannot give an exponential bound on unrestricted
circuit size.
 Also, the lower bound applies to equations valid on the
whole observed variety. A polynomial required only to vanish on the
positive Boolean queries need not vanish on the hypersurface used in
the proof. The distinction persists even though that hypersurface is
obtained by varying only the last few groups of observations.

Finally, deciding membership from these partial linear data is
different from receiving a fully specified form and testing whether
it belongs to the determinant orbit closure. In the negative case
of our reduction every putative lift fails. In the positive case a lift
exists but its construction can require an assignment. The reduction
produces the observations without producing that assignment. This is
why the membership and arithmetic statements can be made
simultaneously without converting one complexity model into the other.

\section{A scalar circuit consequence of the higher-order sections}
\label{cost:sec}

The preceding formula bounds used the degree of one equation. The
higher-order construction allows another use of degree, in which a
single polynomial is differentiated and the outputs of the derivative
circuit are considered simultaneously. This is the classical method of
Strassen \cite{Strassen}, Schnorr \cite{Schnorr} and Baur--Strassen
\cite{BaurStrassen}. We give the proof in the form needed for limits.
The application identifies an explicit scalar polynomial built from
the same determinant observations that give our degree lower bound.

\subsection{The model and a finite-fiber estimate}

Count binary nonscalar products in a division-free circuit over $\C$,
allowing arbitrary affine-linear combinations of previously computed
values and inputs at no cost. A circuit may reuse any value. For a
list of outputs we charge for the whole computation only once.
Border cost at most $s$ means a coefficientwise limit of polynomial
lists of cost at most $s$ in the same variables. Equivalently one can
take Zariski closure at this bound. Indeed $s$ products can be
written as a fixed sequence of products of two affine combinations
of inputs and preceding products, with a final affine combination
for each output. This gives a polynomial parametrization, so the
image is constructible. Degrees are bounded by $2^s$.

\begin{lemma}[Counting simultaneous values]\label{cost:count}
Let $f:\C^D\to\C^D$ be polynomial and suppose that $f(x)=a$
has $B$ distinct solutions at which the Jacobian is nonsingular.
Every circuit computing $f$ simultaneously, including in the border
model, has cost at least $\log_2 B$.
\end{lemma}

\begin{proof}
For an exact circuit introduce one coordinate per charged operation.
In the enlarged space impose its defining equation
\[
                 v_i=L_i(x,v_{<i})\,M_i(x,v_{<i}) .
\]
The two factors are affine. By triangular elimination the resulting
graph is isomorphic to $\C^D$, with output conditions given by
affine equations. The sum of degrees of the components after imposing
the graph and the output conditions is at most $2^s$, by the same
successive intersection bound as in Lemma~\ref{dp:test}.
Each simple solution contributes an isolated point. Thus $B\le2^s$
even if there are other positive-dimensional components.

For the limit argument use a separate small neighborhood of each of
the $B$ simple solutions, with these neighborhoods disjoint. Apply the
implicit function theorem with the coefficients of the polynomial
list as parameters, in the finite-dimensional space of degree at most
$2^s$. Every sufficiently near list has at least one simple solution
in each neighborhood for the same right side $a$. This proves the
bound for limits without any assumption on the other fibers.
\end{proof}

\begin{lemma}[Reverse differentiation]\label{cost:reverse}
If a scalar polynomial has border cost at most $s$, any list of its
first partial derivatives has simultaneous border cost at most $3s$.
\end{lemma}
\begin{proof}
Compute the original values, then propagate the derivative of the
output with respect to each intermediate value in reverse order.
For a product $v=LM$ and an accumulated derivative $b$ at $v$, send
$bM$ to $L$ and $bL$ to $M$. The propagation through affine
combinations, including summation over all uses of an intermediate
value, costs no products. The chain rule proves correctness with at
most two additional products per forward product. Differentiation
is linear and continuous on each bounded degree space.
\end{proof}

\subsection{A polynomial with variable probe directions}

Assume $k\ge70$. Use $h=\lfloor k/10\rfloor$, $2\le r\le\lfloor h/2\rfloor$,
and the blocks of Section~\ref{dp:large}. Put
\[
                   m=(h-r+1)^2,\qquad D=h^2 m .
\]
Let $p$ run over the $h^2$ matrix units of $U_{21}$.
Take as variables the entries of a linear substitution
$T:\Mat_k(\C)\to\Mat_k(\C)$, a list of $m$ matrices
$Z_1,\ldots,Z_m\in U_{43}$, and $D$ scalar weights $y_{pi}$.
The same $Z_i$ are used for every $p$. Define
\begin{equation}\label{cost:polynomial}
 \mathcal P_{k,r}(T,Z,y)
      =\sum_{p}\sum_{i=1}^{m} y_{pi}
          [u^r v^r]\det\!\big(T(I+up+v Z_i)\big).
\end{equation}
Here $u,v$ are coefficient-extraction variables. In particular the
directions giving the lower bound do not have to be built into the
coefficient list as unspecified generic constants.

\begin{theorem}\label{cost:scalar}
The polynomial \eqref{cost:polynomial} has integer coefficients, has
$k^4+2D$ input coordinates and has degree $k+r+1$. It admits
polynomial-size division-free circuits, but its border cost satisfies
\[
                  \underline L(\mathcal P_{k,r})
                       \ \ge\ \tfrac13 D\log_2 r .
\]
In particular for $r=\lfloor h/2\rfloor$ this is
$\Omega(k^4\log k)$, or $\Omega(n\log n)$ in its own number $n$
of variables.
\end{theorem}

\begin{proof}
We first verify the supply of independent equations. Restrict $T$ to
the affine-linear substitutions $1+S$ constructed in
Section~\ref{dp:large} using $L:U_{21}\to U_{34}$ and its negative
adjoint. Each $M_p=Lp$ can be chosen independently in the
$m$-dimensional space $\mathcal M$ of Lemma~\ref{dp:rank}, whose
nonzero members have rank at least $r$. For a variable $Z\in U_{43}$
the coefficient on this family is
\[
            f_Z(M_p)=[t^r]\,(1+t\tr(M_p Z))\det(1-tM_p Z).
\]
Each $f_Z$ is homogeneous of degree $r$ on $\mathcal M$. For each
nonzero $M\in\mathcal M$ some $Z$ makes $MZ$ a rank $r$ projection,
giving $f_Z(M)=(-1)^r(1-r^2)\ne0$.

There is a single choice of $m$ directions for which the $m$ equations
$f_{Z_i}=0$ have no common point of $\mathbb P(\mathcal M)$.
Indeed, for each fixed projective point the vanishing condition is
a proper closed condition on each direction independently. The incidence
in $\mathbb P(\mathcal M)\times (U_{43})^m$ therefore has dimension at
most
\[
                      (m-1)+m(h^2-1)=mh^2-1 .
\]
Its projection misses a nonempty open subset of the tuples of
directions. Fix any tuple in this open set for the remainder of the
lower-bound proof.

By the finite-map argument of Lemma~\ref{dp:test} the map on
$\mathcal M$ with outputs $f_{Z_i}$ has a general fiber of $r^m$
distinct simple points. More explicitly, its homogenization with the
$r$th power of the last coordinate has no base point, and the degree
of the finite map is $r^m$. The affine fibers avoid the hyperplane
at infinity. In characteristic zero the extension of function fields
is separable, so we can choose the target off the branch locus.
The product for all $p$ has a fiber of $r^{mh^2}=r^D$ simple points.

Now apply Lemma~\ref{cost:reverse} to all $y_{pi}$ derivatives of
\eqref{cost:polynomial}. Substitute the fixed tuple of directions,
set the weights to zero and use the indicated affine-linear family
of substitutions $T$, parametrized by $D$ scalar coordinates.
These operations do not increase cost, and they commute with taking
limits. The output list is exactly the product map just considered.
Lemma~\ref{cost:count} gives $3\underline L\ge D\log_2 r$.

Expansion shows integrality. The polynomial is homogeneous of degrees
$k,r,1$ in the three groups $T,Z,y$, respectively, and the construction
shows nonvanishing. For an upper bound one can evaluate each determinant
on a $(k+1)$ by $(k+1)$ interpolation grid for $u,v$ and take a fixed
linear combination. The determinant at each grid point has a polynomial
size circuit, for example by computing traces of the first $k$ matrix
powers and recovering the elementary symmetric functions by Newton's
identities over $\C$. There are polynomially many pairs $(p,i)$.
\end{proof}

The estimate is an application of the classical degree method to a
particular polynomial obtained from the determinant. The $n\log n$
scale is already classical for other scalar polynomials
\cite{BaurStrassen}. The shared directions in \eqref{cost:polynomial}
keep the variable count comparable to the number of free entries of
the substitution. Giving every pair $(p,i)$ a separate direction
would instead introduce $h^2D$ direction variables.

\begin{corollary}\label{cost:param}
Every polynomial map from an affine space with dense image in $J_j$ has simultaneous
border cost $\Omega(k^4\log j)$ for $3\le j\le k$. The same bound
holds if one parametrizes just the closure of a general linear
projection of $J_j$ to dimension $\dim J_j+1$.
\end{corollary}
\begin{proof}
Let $W$ denote either variety and let $s=\dim W$. A dominant polynomial
map from affine space to $W$ remains dominant on a suitable affine
$s$-plane. In fact at a point mapping to a smooth point where the
differential has rank $s$ choose an $s$-dimensional complement to the
kernel. Such points exist by generic smoothness over $\C$.
The restricted map is generically finite. Its full-rank locus maps
onto a set containing a dense open subset of $W$. A general affine
linear cut of codimension $s$ meets $W$ transversely in $\deg W$
points inside that open set. Compose the restricted map with these
$s$ affine equations and choose one full-rank preimage of each
intersection point. This gives at least $\deg W$ simple roots.
Apply Lemma~\ref{cost:count} and Theorem~\ref{dp:main}.
\end{proof}

For a parametrization listing many outputs, their linear span can
itself force a large circuit. The projection in
Corollary~\ref{cost:param} retains the degree bound with only
$O(k^4)$ outputs. The scalar construction avoids having to list those
outputs at all. Neither argument bounds the cost of a separator by the
cost of parametrizing the variety.

\section{Further questions}\label{end:questions}

\paragraph{Leading constants in the degree.}
The estimates leave open whether
\[
                  \frac{\log\deg Z_k}{k^4\log k}
\]
has a limit. The parametrization bounds the limsup by one.
Our choice of disjoint matrix blocks and independent minimum-rank
conditions gives a strictly positive liminf. One can vary the block
sizes. Within this approach it costs parameters both to allocate
separate trace-dual spaces and to avoid the low-rank locus. A useful
intermediate problem is to determine the maximum dimension of a
linear space of allowable shears on which order-$j$ homogeneous
readings of degree comparable to $j$ have no common nonzero zero.

\paragraph{Equations before and after projection.}
For the original determinant orbit closure there is a gap between
the known separating-degree lower bound cited in
Section~\ref{ctx:context} and the upper bound coming from its degree.
One can ask whether a lower bound with logarithm of order $k^4$ holds
in its original coefficient space. Pulling back a high-degree equation
from the projected variety supplies an equation upstairs. To deduce
a lower bound one would have to control all the other equations as
well. In the signed-root construction the missing third-order
parameters are precisely coordinates in which the equations have a
short description. A method that allows unrestricted access to those
coordinates must therefore address a different obstruction.

\paragraph{Coordinate observations.}
Our explicit observed families use linear combinations. A more
restrictive question is how much of the degree of $J_j$ can be
retained by selecting a subset of the monomial coefficients in a
single basis. A general linear projection achieves the full degree,
but a selection in one basis has fewer choices. Already at order four
one can ask whether a single basis and a coordinate subset suffice
for the combination of multiplicity and pointwise separation in
Theorem~\ref{cnt:main}.

\paragraph{Local geometry of the projection.}
For the square and linear observations the normalization gives the
multiplicity and the preimage of the singular locus over the pins.
A finer invariant is the completed local ring at a point with several
lifts. For example, which intersections of tangent spaces of three or
more of the branches in Corollary~\ref{loc:branches} lift to smooth
intersections of the same dimension?
 The column matroid records
the multiplicity at a general point of a coordinate
subspace. It would be useful to determine what further data on $A$
control the intersection of branches away from those subspaces.

\section*{Disclosure}
AI systems assisted with proof development, literature review,
drafting and consistency checks. The text was primarily generated
with AI assistance. The mathematical review was informal. The proofs
have not been formally verified.

\begingroup\small\raggedright\endgroup

\end{document}